\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.13in,top=1.05in,bottom=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[final]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp persistence and the cost of the first reading for nonlinear surfaces and Dyson particles},
 pdfauthor={Mark Gladden - Astra 6.3}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\cE}{\mathcal E}
\newcommand{\op}{o_{\Prob}}
\newcommand{\Op}{O_{\Prob}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{\LARGE\bfseries Sharp persistence and the cost of the first reading for nonlinear surfaces and Dyson particles}
\author{Mark Gladden - Astra 6.3\\[3pt]\normalsize EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We ask how likely it is that the readings at offsets $1,\ldots,\lfloor T\rfloor$ all exceed the first reading on the same trajectory. We study a fixed site of a surface started at zero on $\mathbb Z^2$ and a tagged circular Dyson particle started from equal spacing. The bond potentials are homogeneous along each axis, even and twice continuously differentiable, with curvature between two strictly positive constants. For the particle we take fixed $\beta\ge1$, period $N$ and horizon $T=N^a$ with fixed $0<a<1$. We allow the continuous lift with or without subtraction of the mean displacement. For both systems the negative log probability with no wait is asymptotic to $2(\log T)^3/(3\pi^2)$. The surface result also holds under continuous monitoring from time one. We prove the shared coefficient by controlling the response to changes of the Brownian drivers on the scale of the rare event. A wait of $d/\log T$ for fixed $d>0$ reduces the surface coefficient and leaves the particle coefficient unchanged. At a fixed positive wait the surface cost has order $(\log T)^2$, while the particle cost retains order $(\log T)^3$ with a smaller coefficient. For every deterministic surface age $w$ we give an equivalent in terms of a one-point tail at age $\min(w,T)$. The two waiting laws reflect the different costs of moving one site and displacing an ordered group of particles.
\end{abstract}

\section{The two records}\label{sec:records}

Take a first reading at age $w$ and compare all later readings with it.
For a real observable $Y$, define
\begin{equation}\label{event}
 E_w=\bigcap_{j=1}^{\lfloor T\rfloor}\{Y(w+j)>Y(w)\},
 \qquad C_T(w)=-\log\Prob(E_w),\qquad L=\log T .
\end{equation}
Use natural logs and let $T\to\infty$. The evolution from time zero through
$w$, called the prelude, enters both sides of every comparison.

For the \emph{surface}, start at $X_0\equiv0$ on $\Z^2$ and set $Y(t)=X_t(0)$.
With independent standard Brownian motions, the equation is
\begin{equation}\label{surface}
 dX_t(x)=b(X_t)(x)\,dt+\sqrt2\,dB_t(x),\qquad
 b(u)(x)=\sum_{y\sim x} F_{i(x,y)}(u(y)-u(x)).
\end{equation}
Here $i(x,y)$ is the axis of the bond. On each axis use one fixed
force $F_i=V_i'$ with $V_i$ even and $C^2$ on $\R$ and
$0<\lambda\le V_i''\le\Lambda<\infty$.
Let $2D$ be the limiting covariance per unit time of the variable-speed
walk in the backward stationary zero-slope tangent rates.
Section~\ref{sec:surface} constructs this walk and shows that $D$
is diagonal and positive definite. Write $p^D_t$ for the lattice
kernel from zero with rate $D_{ii}$ to each neighbor on axis $i$.

For the \emph{particle}, use $N$ continuously lifted coordinates
$X_{i+N}=X_i+N$ with $X_i(0)=i$. With one independent standard Brownian
motion per label modulo $N$, take
\begin{equation}\label{dyson}
 dX_i=dB_i+b_i(X)\,dt,\qquad
 b_i(X)=\frac{\beta\pi}{2N}\sum_{j\ne i}
             \cot\frac{\pi(X_i-X_j)}{N}.
\end{equation}
The sum is over one period. Set $U_i=X_i-i$ and
$\bar U=N^{-1}\sum_{i=0}^{N-1}U_i$. We use either $Y=U_0$ or
$Y=U_0-\bar U$. In every particle limit
\[
 \beta\ge1\ \text{is fixed},\qquad T=N^a,\quad 0<a<1\ \text{fixed},
 \qquad N\longrightarrow\infty .
\]
In both models $w$ is deterministic and need not be integral.
We make no particle assertion for continuous monitoring, a growing
wait, a horizon comparable to $N$ or a regime allowing collisions.

\subsection{Principal results}
Define the constants for each model by
\begin{equation}\label{constants}
 g=\begin{cases}
 (4\pi\sqrt{\det D})^{-1}&\text{surface},\\
 (\beta\pi^2)^{-1}&\text{particle},
 \end{cases}
 \qquad m=\sqrt{2g},\qquad A=\frac{g\pi^2}{2}.
\end{equation}
For $z\ge0$ put
\begin{equation}\label{phi}
 \Phi(z)=\frac1{2A}\int_0^1(mx-z)_+^2\,dx
        =\frac{(m-z)_+^3}{6mA},\qquad r_+=\max(r,0).
\end{equation}
We also use the surface endpoint action
\begin{equation}\label{action}
 I_t(r)=\inf\left\{\frac14\int_0^t\norm{\dot u_s-b(u_s)}_2^2\,ds
     \ \middle|\ u_0=0,\ u_t(0)\le-r\right\},\qquad t>0,\quad r\ge0 .
\end{equation}
Paths are absolutely continuous in $\ell^2(\Z^2)$. Equivalently one
adds $\sqrt2\, f$ to the noiseless drift and pays $\norm f^2/2$ in
space-time $L^2$.

\begin{theorem}[Flat start and the first reading]\label{thm:main}
In both models,
\begin{equation}\label{common}
 C_T(0)\sim \Phi(0)L^3=\frac{2}{3\pi^2}L^3,\qquad
 \frac{1}{L}\max_{1\le j\le\lfloor T\rfloor}(\pm Y(j))
 \ \xrightarrow{\Prob}\ m
\end{equation}
for each sign separately. For the surface, the same cost holds for
$X_t(0)>0$ at all real times $1\le t\le T$.

For fixed $d>0$ the entries give equivalents of $C_T(w)$ using each model's constants.
\begin{center}
\normalfont
\setlength{\tabcolsep}{11pt}
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}lll@{}}
\toprule
Wait & Surface & Particle\\
\midrule
$d/L$ & $\displaystyle L^3\min_{z\ge0}\left\{\frac{z^2}{4d}+\Phi(z)\right\}$
 & $\Phi(0)L^3$\\
$d$ & $I_d(mL)\asymp L^2$
 & $\displaystyle L^3\min_{z\ge0}\left\{\frac{z^3}{6d}+\Phi(z)\right\}$\\
\bottomrule
\end{tabular}
\end{center}
At the surface wait $d/L$ and the particle wait $d$,
$-Y(w)/L$ given $E_w$ converges in probability to the unique minimizing
$z\in(0,m)$. For the surface it solves $mAz=d(m-z)^2$. For the particle
the minimizer and minimum are
\begin{equation}\label{tagopt}
 z_*=\frac{m\sqrt d}{\sqrt d+\sqrt{mA}},\qquad
 \frac{\Phi(0)}{(1+\sqrt{d/(mA)})^2}.
\end{equation}
\end{theorem}

\begin{theorem}[Surface ages]\label{thm:ages}
For every deterministic $w=w(T)\ge0$, put $U=w\wedge T$ and
$\cB_t(r)=-\log\Prob(X_t(0)\le-r)$ with the value $+\infty$ for
probability zero. Then
\begin{equation}\label{allages}
 C_T(w)\sim\inf_{0\le z\le m}\{\cB_U(zL)+L^3\Phi(z)\}.
\end{equation}
If $wL\to0$ the answer is $\Phi(0)L^3$ to leading order. If
$wL\to d\in(0,\infty)$ the surface formula for $d/L$ still holds.
If $wL\to\infty$, then $C_T(w)\sim\cB_U(mL)$. In particular
\begin{align}
 C_T(w)&\sim m^2L^2/(4w)
       &&(w\to0,\ wL\to\infty),\label{intermediate}\\
 C_T(w)&\sim L^2/\log U
       &&(\log U/\log L\to\infty).\label{old}
\end{align}
Section~\ref{sec:split} gives a deterministic equivalent when
$w_0\le w\le L^p$ for fixed $w_0,p>0$. If also
$F_i(r)/r\to c_i$ as $|r|\to\infty$, write
$g_c=(4\pi\sqrt{c_1c_2})^{-1}$ and let $p^c$ have axis rates $c_i$.
Then for fixed $d,p>0$,
\begin{align}
 C_T(d)&\sim\frac{m^2L^2}{2\int_0^{2d}p^c_u(0)\,du},\label{fixedexplicit}\\
 C_T(L^p)&\sim
 \frac{m^2L^2}{2\log L\,\{g_c\min(p,2)+g(p-2)_+\}}.\label{growexplicit}
\end{align}
Under the basic curvature bounds alone $C_T(d)/L^2$ need not converge.
\end{theorem}

Only the predictor in \eqref{allages} truncates the age. For instance
$w=T^\rho$ with fixed $\rho>1$ gives cost asymptotic to $L$, whereas
the one-point cost at age $w$ and depth $mL$ is asymptotic to $L/\rho$.
The optimization in \eqref{allages} concerns the unconditional event.

\begin{example}\label{ex:units}
Take $V_i(r)=r^2/2$, $\beta=2$ and $d=1$. Then $D$ is the identity.
The surface has $m=1/\sqrt{2\pi}$ and $A=\pi/8$. Writing $z=mq$,
the surface optimizer at $w=1/L$ solves $Aq=(1-q)^2$.
Thus $q=(2+A-\sqrt{A^2+4A})/2$, and the cubic coefficient is
approximately $0.01818$. The tag has $m=1/\pi$, $A=1/4$ and still
pays $2/(3\pi^2)\simeq0.06755$ in cubic units at that wait.
At $w=1$ its coefficient becomes approximately $0.003270$ by
\eqref{tagopt}. The surface now pays in squared-log units, with
denominator determined by the return kernel in \eqref{fixedexplicit}.
\end{example}

\subsection{Mechanism and related results}

At log age $s=\log t$, a typical low reading even in a small fraction
of a unit log interval is about $-ms$. Its location depends on the
realized noise. To raise these readings together one needs the inner
products of the responses to changes of noise. At separated log times
their limit is
\[
 K(r)=g\log\coth(|r|/2)\quad(r\ne0),\qquad \int_\R K(r)\,dr=A .
\]
For a favorable reference $-zL$, the height needed at age $s$ is about
$(ms-zL)_+$. Half the integral of its square divided by $A$ gives
\eqref{phi} in cubic units. This explains the cancellation at $z=0$.
The argument will use an operator bound for \emph{all} choices of a low
reading per interval. An error small in probability at one point could
still cover the entire event $E_w$.

We take the order $C_T(0)\asymp L^3$ for the fixed surface site as
prior work. The proof of the coefficient below is independent of
that bound. For the harmonic
covariance and the earlier bounds attributed to Sakagawa \cite{Sak},
see Dembo and Mukherjee \cite[(1.15)--(1.17), Corollary 1.10 and
Remark 1.11]{DM}. For the harmonic trace at rest, \eqref{covs}
gives correlation tending to $1/2$ at physical lag $\sqrt t$
and to zero at fixed nonzero log lag.
The stationary Gaussian persistence and capacity results of
Feldheim, Feldheim and Muirhead \cite[Theorems 1--2 and Lemma 3.1]{FFM}
give a related use of a collective shift. The variance and the scale
of local correlations here both change with log age. Krug et al.\
\cite[(3)--(5)]{Krug} distinguish transient and steady persistence
relative to a previous height. The record here retains the exact
finite-age reference.

For particles, the crystal calculation has a direct precursor in the
linearized circular gas of Touzo, Le Doussal and Schehr
\cite[(84)--(85), (187)--(191)]{TLS}. In our units the centered
one-label Gaussian covariance from that calculation is
\[
 \frac1{2N}\sum_{k=1}^{N-1}
 \frac{e^{-\lambda_k|t-t'|}-e^{-\lambda_k(t+t')}}{\lambda_k},
 \qquad \lambda_k=\beta(\pi/N)^2 k(N-k).
\]
The quenched current prediction in Dandekar, Krapivsky and Mallick
\cite[(76)--(77)]{DKM} also gives the scale $1/(\beta\pi^2)$.
Katori \cite[Theorem 1.4 and \S6]{Kat} treats equidistant circular
data at $\beta=2$. The observable here keeps the lift of a particular
label. For comparison with homogenization of Dyson propagators see
Landon, Sosoe and Yau \cite[\S3.5 and Theorem 3.11]{LSY}. Our estimates
must allow changes of the driving paths with squared norm of order
$L^3$, even when chosen after seeing the whole realization.

There is also a precedent for the cubic one-reading cost. The
impenetrable Brownian file in Krapivsky, Mallick and Sadhu
\cite[(68) and \S6]{KMS} gives the far-tail expression $r^3/(6w)$
at density one and variance $w$ per free particle. In their variables
the large-displacement expression is
$\sqrt{4t}(r/\sqrt{4t})^3/3$ with $2t=w$. To see the cost at our
two waits directly, use the rank representation of Sadhu and Derrida
\cite[\S2]{SD}. Sort independent normal endpoints from the integers
in that model. Take labels $-M,\ldots,M$ and
the middle rank, with $M\ge r$ for a positive integer $r$. Initially
$M-r+1$ particles are at or below $-r$. To place the middle rank
there requires at least $r$ gains from the right. For $0<w\le d$, summing over
ordered initial distances bounds the probability above by
\[
 \prod_{i=1}^r\sum_{k\ge i}e^{-k^2/(2w)}
 \le C_d^r\exp\left(-\sum_{i=1}^r i^2/(2w)\right).
\]
Requiring the nearest $r$ gains and no losses suffices. The no-loss
probability is bounded below by a positive infinite product by Gaussian
tails, including a factor $1/2$ at the cut. The Gaussian lower tail
bound for the required gains adds at most
$O_d(r\log(2+r/\sqrt w))$ in negative log probability.
The bounds are uniform in $M$ and pass to the infinite file,
since only finitely many endpoints cross the cut almost surely
by summability. This explains the prediction at $r\asymp L$. In \eqref{dyson} we
must control the cotangent drift, the first recovery and the later
memory of the configuration.

\paragraph{Proof route.}
Section~\ref{sec:method} gives the common calculation. For the surface
we compare secant equations to the stationary tangent walk in
Sections~\ref{sec:surface}--\ref{sec:ray}.
For the particle we integrate derivatives along segments of
\emph{driving paths} in Section~\ref{sec:particle}. Moving the cuts
of a test function to open gaps controls singular rates.
Section~\ref{sec:early} uses a local particle count for the very
first tests. A coarse smoothing bound for secants then suffices to
discard the memory of a displaced crystal in Section~\ref{sec:tagwait}.
The two actions are charged on disjoint pieces of a single change
of the noise. Sections~\ref{sec:short}--\ref{sec:split} treat the
surface prelude at successively different scales.
Section~\ref{sec:density} separates optimization of the reading
from conditioning on its exact value.

All our observation sites and labels are prescribed. Allowing a
different positive site anywhere in a growing square at each date
changes the event. In particular our estimates of the extremes to
error $o_{\Prob}(L)$ do not resolve the finer scales of the
fourth-root window even for a harmonic surface. Choosing a site
with delayed information and separate threshold probes would also
require specifying the information available to the observer.
Neither experiment enters the proofs.

\section{From selected readings to a probability}\label{sec:method}
On any finite time interval use the Hilbert norm
$\norm h^2=\int\sum_i h_i(u)^2\,du$ and write $B+h$ for the driver
with $\int_0^\cdot h(u)\,du$ added. The index counts sites or labels.
A subscript interval restricts this norm in time, while $\norm v_2$
denotes the spatial Euclidean or $\ell^2$ norm. A superscript $h$
indicates the change of driver. Throughout, constants may
depend on the fixed model parameters. We use the following two Gaussian
facts.

\begin{itemize}
\item A set of probability at least $1/2$ enlarged by the ball of
radius $r$ misses probability at most $e^{-r^2/2}$
\cite[Theorem 1]{FO}. More generally, for probability $p$ the bound is
$\mathcal N(-r-\mathcal N^{-1}(p))$, where $\mathcal N$ is the standard
normal distribution function. The version with $p\ge0.49$ suffices for
our concentration estimates. A function of Lipschitz constant $\sigma$
in the shift norm has subgaussian tails about a median and hence about
its mean, since the two centers differ by $O(\sigma)$.
\item If a deterministic $h$ makes an event have probability at least
$1/2$, the original negative log probability is at most
\begin{equation}\label{CM}
 \tfrac12\norm h^2+2\norm h+\log4 .
\end{equation}
Indeed retain $|\int h\,dB|\le2\norm h$ in the Cameron--Martin
formula. The retained intersection has probability at least $1/4$.
\end{itemize}
In the enlargement arguments we can start with Borel subsets of
arbitrarily close probability, and use completed probabilities.
The countable Brownian product can equivalently be realized on continuous
paths in an exponentially weighted $\ell^2$ space. Its shift norm is
the one above, by independence of the coordinates and the Brownian
Cameron--Martin formula.

We use enlargement in two directions. Suppose $a_T\to\infty$ and
no shift with $\norm h^2/2\le c a_T$ from a set of probability
at least half reaches an event $E$. Then $\Prob(E)\le e^{-c a_T}$.
Conversely, once $\Prob(E)=\exp(-(I+o(1))a_T)$ is known, the
enlargement of any such set with $c=I+\eta$, $\eta>0$, covers all
but at most $e^{-(\eta+o(1))a_T}$ of the conditional probability
given $E$. The original sets can include estimates for freely
evolving systems restarted at deterministic cuts. The same $h$ has
to meet all constraints, and its squared norm adds over the disjoint
time intervals. This is why no independence of the reading and
the subsequent survival event is needed.

\subsection{A Gaussian maximum estimate}\label{sub:tree}
We detail the leading estimate used here. Sharper results for
log-correlated arrays include \cite[Theorem 1.2]{DRZ}.
Consider centered Gaussian readings on an interval of consecutive
integers of length $J$, with $\log J=k+O(\log L)$,
$k/\log L\to\infty$, and
\begin{equation}\label{dist}
 \var G_i\le gk+C,\qquad
 \E(G_i-G_j)^2\ge 2g\log(1+|i-j|)-C .
\end{equation}
Suppose $J\le C'e^k$. For each fixed $\epsilon>0$, the maximum
of either sign belongs to $[(m-\epsilon)k,(m+\epsilon)k]$
except with probability $O_\epsilon(e^{-c_\epsilon k})$ for large $L$.
The upper estimate is the Gaussian union bound.

For the lower estimate fix a large even integer $q$ and a fixed
integer $H\ge q e^{C/(2g)}$. Use offsets $Hj$ where $j$ has
$n=\lfloor\log_q(J/H)\rfloor$ digits in base $q$, each in
$\{0,2,\ldots,q-2\}$. The separation of two offsets first differing
with $l$ digits still to read, including the differing digit, is at
least $H q^{l-1}$. Thus the squared distances dominate those of the
leaf values of a Gaussian tree with branching $q/2$ and independent
edge increments of variance $g\log q$. To compare expected maxima,
interpolate the covariance matrices linearly from tree to observations.
For the expected function $\tau^{-1}\log\sum_j e^{\tau x_j}$,
Gaussian integration by parts gives derivative
$\frac{\tau}{4}\sum_{i,j}\E[p_i p_j]\Delta_{ij}$, with
$p_i=e^{\tau x_i}/\sum_j e^{\tau x_j}$ and $\Delta_{ij}$ the increase
in squared distance. This is nonnegative. Send $\tau\to\infty$.
Following the best edge at each vertex of the tree gives the lower
bound
\[
 n\sqrt{g\log q}\,\E\max_{1\le i\le q/2}\xi_i
\]
for independent standard normals $\xi_i$. The last expectation is
asymptotic to $\sqrt{2\log(q/2)}$ by the normal tail bounds and
independence. Choose $q$ large and then $L$ large. This gives mean
at least $(m-\epsilon/2)k$. The maximum has Lipschitz constant at
most $\sqrt{gk+C}$ in standard normal coordinates. Concentration
finishes the estimate. It applies simultaneously to polynomially many
such intervals in $L$.

For clarity, here is the covariance calculation we will use to
verify \eqref{dist}. Suppose the ages $t_i$ are spaced one unit
apart in $[c e^k,C e^k]$ in chronological order. Suppose also
that $\var G_i=gk+O(1)$ and
\[
 \E G_iG_j\le C'+g\int_{1\vee |t_i-t_j|}^{t_i+t_j}\frac{du}{u}.
\]
The latter is at most $gk-g\log(1+|i-j|)+O(1)$. Subtracting
twice this upper bound from the sum of the variances proves
\eqref{dist}. In our applications the covariance integral at
lags below one costs $O(1)$, as does the integrated error in
the return kernel above one.

\subsection{A common estimate for a fresh start}\label{sub:fresh}
Here is the exact form of the reduction. Use a trace $Z(t)$ started
from the specified deterministic initial state. In this section
the comparison at log age $s$ has a deterministic nonnegative row
$Q_s$ supported in physical times $[0,e^s]$. A row is an element of
the shift Hilbert space. Suppose that on a set of drivers of probability
tending to one, for $\norm f\le C_* L^{3/2}$ with any fixed $C_*$,
\begin{equation}\label{response}
 Z^f(e^s)-Z(e^s)=\ip{R_s}{f},\qquad R_s\ge0 .
\end{equation}
The rows can depend on the driver and on $f$. We allow averages of
rows along one segment, or passage to limits of the resulting
inequalities by continuity. For real-time surface tests we require the
bounds at real receivers, for the tag only at integer physical times.
Actual rows vanish beyond their receiving times. For the particle
we use this reduction on $U_0$ before subtracting the mean.

Set $S_0=L^{300}$, $s_0=\log S_0$ and
$\delta\asymp L^{-8}$. The large powers keep the error estimates
separate. We use the following properties.
\begin{enumerate}
\item For every fixed $\theta\in(0,1)$ partition $[\theta L,L]$ into
equal cells of width $\delta$ by rounding the count up from
$(1-\theta)L^9$. In each cell $I_i$ there is an integer $t_i$
with $s_i=\log t_i\in I_i$ and
\begin{equation}\label{dips}
 -Z(t_i)\ge ms_i-o(L).
\end{equation}
At all the required times $1\le t\le T$,
$|Z(t)|\le m\log t+o(L)$. These are free-law estimates, with
probability tending to one. We use deterministic vanishing tolerances
by diagonal choice.
\item On $[s_0-M,L+M]$ for each fixed $M>0$, take actual rows only
through $L$, and allow comparison rows on the extended interval.
Compute products on the full time axis with rows extended by zero.
The comparison rows use their full support even when $s>L$.
All products of two rows $P_s,P'_{s'}$ of either type are bounded
by $CL^4$, and for $|s-s'|\ge\delta$ also by $C J(s-s')$, where
\begin{equation}\label{envelope}
 J(r)=-\log(1-e^{-|r|}).
\end{equation}
The bound holds for any width comparable to $L^{-8}$, with
envelope constant independent of the fixed extension $M$ for
large enough $L$. Uniformly for
$0<\eta\le |s-s'|\le M$ at fixed $\eta,M$,
\begin{equation}\label{separated}
 \ip{P_s}{P'_{s'}}=\mathcal K(s-s')+o(1).
\end{equation}
The kernel is even, continuous away from zero and nonnegative, with
$0<\mathcal A=\int_\R\mathcal K<\infty$. Usually $\mathcal K=K$ and
$\mathcal A=A$. All row bounds for a single change $f$ hold
simultaneously over the allowed changes.
\end{enumerate}

\begin{lemma}[Late comparisons]\label{lem:late}
Assume the preceding properties. Fix $0<\theta<1$.
If $Z^f(j)\ge-zL-o(L)$ on the integer ages $e^{\theta L}\le j\le T$,
then on the stated high probability sets
\begin{equation}\label{need}
 \frac{\norm f^2}{2L^3}\ge
 \frac{1}{2\mathcal A}\int_\theta^1(mx-z)_+^2\,dx-o(1).
\end{equation}
This is uniform for $\norm f\le C_*L^{3/2}$ and bounded $z\ge0$,
including choices made from the paths. Conversely, take any
deterministic $s_*\in[s_0,L]$ with $s_*/L\to\rho<1$.
For fixed $z\ge0$ and $\epsilon>0$ there is a
nonnegative deterministic $f$ such that with probability tending to
one $Z^f(t)\ge-zL+\epsilon L$ at all required ages in $[e^{s_*},T]$, with
\begin{equation}\label{suff}
 \frac{\norm f^2}{2L^3}\le
 \frac{1}{2\mathcal A}\int_\rho^1\big((mx-z)_++4\epsilon\big)^2\,dx+o(1).
\end{equation}
Unless specified otherwise we use $s_*=s_0$ and $\rho=0$.
\end{lemma}

\begin{proof}
For any one choice $s_i$ per cell the matrix
$(\delta\ip{R_{s_i}}{R_{s_j}})_{ij}$ has row sums bounded by
$\mathcal A+o(1)$. The same and the two neighboring cells contribute
$O(\delta L^4)$. The other terms at distances below $\eta$ and above
$M$ contribute at most
\[
 C\left(\int_0^{2\eta}J(r)\,dr+\int_{M/2}^{\infty}J(r)\,dr\right)
\]
by monotonicity, starting the sum at distance $\delta$.
On the remaining range \eqref{separated} gives a Riemann sum with
uniform error $o(1)$ since its total length is bounded. The incomplete
range near an endpoint can only decrease the limiting upper bound.
Take $L$ large, then $\eta$ small and $M$ large. Write $G$ for this
matrix and $Bf=(\sqrt\delta\ip{R_{s_i}}{f})_i$ with the selected
rows held fixed. Symmetry and $2|xy|\le x^2+y^2$ give
$\ip{v}{Gv}\le\sum_i v_i^2\sum_j G_{ij}$ for every real vector $v$.
Since $BB^*=G$, we have
\[
 \sum_i\delta|\ip{R_{s_i}}{f}|^2\le(\mathcal A+o(1))\norm f^2 .
\]
If the response is integrated over a segment, the triangle inequality
in this weighted Euclidean norm gives the same bound. At the free
lows \eqref{dips} the positive parts of the required increases are
at least $(ms_i-zL-o(L))_+$. After division by $L$ these bounds
differ from $(ms/L-z)_+$ by $o(1)$ uniformly for $s\in I_i$.
Summing their squares with weights $\delta/L$ gives
\eqref{need}. This is an additive estimate even when the integral
vanishes. In particular the location of each dip can depend on
the entire unshifted sample.

For the reverse direction take the restriction to $[0,T]$ of
\begin{equation}\label{lift}
 \frac1{\mathcal A}\int_{s_*-M}^{L+M}
       \big((mu-zL)_++4\epsilon L\big)Q_u\,du .
\end{equation}
Put $I=[s_*-M,L+M]$ and $a(u)=(mu-zL)_++4\epsilon L$.
For fixed extension $M$, the continuous row-sum bound on $I$ follows
by the same splitting, with $|s-s'|\le2\delta$ costing
$O(\delta L^4)$ and an independently chosen large tail cutoff.
Thus $2xy\le x^2+y^2$ gives
\[
 \norm f^2\le \frac{1}{\mathcal A^2}\int_I a(u)^2
             \int_I\ip{Q_u}{Q_v}\,dv\,du
 \le\frac{\mathcal A+o(1)}{\mathcal A^2}\int_I a(u)^2\,du .
\]
The added strips contribute $O_M(L^2)$ to the last integral,
giving \eqref{suff}. Restriction can only lower the norm and
leaves each pairing with an actual receiver unchanged. In
particular this estimate places $f$ in the allowed ball for a
sufficiently large fixed $C_*$. At a receiver $s\in[s_*,L]$ retain just
$\eta\le |u-s|\le M$. Positivity permits this and the extension
supplies the entire range even for $s=L$. The weight varies there
by at most $mM$. Choose $\eta,M$ so the omitted fraction of kernel
mass is less than $\epsilon/(m+4\epsilon+1)$. By \eqref{separated}
the rise is at least $(ms-zL)_++2\epsilon L$ for large $L$.
The free upper estimate proves the assertion.
\end{proof}

For the fixed site and tag,
$K(r)=2g\sum_{n\ge1,\ n\ {\mathrm{odd}}} e^{-n|r|}/n$. Hence
$\mathcal A=4g\sum_{n\ge1,\ n\ {\mathrm{odd}}}n^{-2}=g\pi^2/2$.
Sending $\theta$ to zero in \eqref{need} recovers \eqref{phi}, with
error at most $m^2\theta^3/(6A)$. In particular
\[
 \frac{1}{2A}\int_0^1 m^2 x^2\,dx
 =\frac{m^2}{6A}=\frac{2g}{3g\pi^2}=\frac{2}{3\pi^2}.
\]
Only bounded intervals of separated log lags need to be approximated
at any fixed accuracy. No rate in \eqref{separated} is required.

\section{The surface response under changes of noise}\label{sec:surface}

\subsection{Pathwise equations and deterministic estimates}
On each finite horizon the Brownian paths are continuous in
$\ell^2(e^{-|x|})$ almost surely, by summability and the Brownian
maximal inequality. The drift in \eqref{surface} is Lipschitz there
since neighbor translations are bounded. The integral equation gives
a unique continuous solution map by Picard iteration. Given two inputs
$B+h,B+k$, form symmetric conductances on bonds $e$ of axis $i$,
\[
 c_e(s)=\int_0^1 V_i''\big((1-u)\nabla_e X^k_s+
                                   u\nabla_e X^h_s\big)\,du ,
\]
where $\nabla_e u=u(y)-u(x)$ on the oriented edge $e=(x,y)$.
The conductance is independent of orientation by evenness.
In sums over bonds we count each once, choosing the positive axis.
Put $\cL_c v(x)=\sum_{y\sim x}c_{xy}(v(y)-v(x))$.
The difference solves the linear equation with generator $\cL_c$
and source $\sqrt2(h-k)$. At $z=(t,x)$ let $p^c_z(u)$ start from
$\delta_x$ at $u=0$ and solve
$\partial_u p=\cL_{c(t-u)}p$. Then
\begin{equation}\label{surfrow}
 X^h_t(x)-X^k_t(x)=\ip{R^c_z}{h-k},\qquad
 R^c_z(s,y)=\sqrt2\,\ind_{0\le s<t}\,p^c_z(t-s,y).
\end{equation}
This follows by transposing the propagator in variation of constants.
It is valid simultaneously for all shifts, including shifts depending
on the future. The pairing is an ordinary integral. In particular it
does not represent the unforced height as an It\^o integral against a
future-dependent kernel. Nonnegative changes give nonnegative rises.

We record the deterministic parabolic inputs. In either time
orientation, for symmetric measurable rates in $[\lambda,\Lambda]$,
the propagator preserves mass in both variables and
\begin{equation}\label{heat}
 0\le p^c_z(u,y)\le \frac{C}{1+u}
              \exp\left(-\frac{c_0|x-y|}{\sqrt{1+u}}\right).
\end{equation}
For $u\ge1$ use Delmotte and Deuschel
\cite[\S1 and Propositions 4.2--4.3]{DD} on the full lattice.
The edges form a fixed finite set of step directions generating
$\Z^2$. Taking the exponential parameter of order $(1+u)^{-1/2}$
in the kernel bound gives \eqref{heat}, since the time penalty
is bounded at that choice. For $u<1$ dominate the number of jumps by
a Poisson variable of mean $4\Lambda u$. This domination also
excludes explosion. Reversing the clock transposes the evolution
by symmetry of each instantaneous generator, giving both mass
identities.

We use the interior energy and H\"older estimates
of \cite[Propositions 2.1 and 2.4]{AD}. On a cylinder of spatial
radius $r$ and duration $r^2$, $r\ge1$, a caloric function $v$
satisfies on a fixed smaller cylinder
\[
 \big(\operatorname{avg}|\nabla v|^2\big)^{1/2}
 \le C r^{-1}\big(\operatorname{avg}_{\mathrm{larger}}|v|^2\big)^{1/2}.
\]
Its oscillation between points of parabolic distance $d_0\ge1$ in
the interior is bounded by $C(d_0/r)^\alpha$ times the larger
root mean square, for some $0<\alpha<1$. We use
$\max(1,|x-x'|+\sqrt{|t-t'|})$ for this distance and may include the terminal
face in the direction of evolution by continuity. All constants are
uniform in the frozen conductances. The energy estimate alone on a
slab $r^2\le u\le4r^2$ gives, in an annulus of radii $ir,(i+1)r$
about the pole,
\begin{equation}\label{shell}
 \int_{r^2}^{4r^2}\sum_{\mathrm{annulus}}|\nabla p^c_z(u)|^2\,du
 \le C r^{-2}(1+i)^C e^{-c_0 i}.
\end{equation}
Indeed cover by $O((1+i)^2)$ cylinders of radius a small multiple of
$r$ with enlargements above lag $r^2/2$, and apply \eqref{heat}
on each. Constants in exponential bounds may decrease from line to line.
One may extend the coefficients past the available slab to use these
estimates.

The squared norm of a row is at most $C\log(1+t)$ by mass and
\eqref{heat}. There is also a bound independent of the age for a
difference of nearby readings. If $W=X^h-X^k$, then
\begin{equation}\label{osc}
 |W_t(x)-W_{t'}(x')|\le
 C\norm{h-k}\sqrt{\log(2+|t-t'|+|x-x'|^2)} .
\end{equation}
Indeed set $b_0=1+|t-t'|+|x-x'|^2$ and measure common lags $u$
from the earlier endpoint. For $u\ge b_0$ the two rows at the same
noise time differ entrywise by at most
$Cu^{-1}(b_0/u)^{\alpha/2}$. Use the column from that noise site,
caloric in the output variables, with \eqref{heat} on scale
$c\sqrt u$ for $u\gg b_0$, and \eqref{heat} directly otherwise.
The $\ell^1$ difference is bounded, so the integrated squared
$\ell^2$ error there is $O(1)$. On the remaining lags integrate
the individual squared bounds. In particular at one site
\begin{equation}\label{oldcancel}
 \norm{p^c_{w,0}(u)-p^c_{w+j,0}(u+j)}_\infty
 \le Cu^{-1}(j/u)^{\alpha/2},\qquad w\ge u\ge j\ge1 .
\end{equation}
The same conductance field must be used at both endpoints.

By oddness and Gaussian concentration, free heights are subgaussian
with scale $C\sqrt{\log(1+t)}$, gradients with scale $C$, and
increments with the scale in \eqref{osc}. The maximum change of a
height over any unit interval from its starting value has $L^q$ norm
at most $C\sqrt q$ for $q\ge2$. Indeed bound the drift by the sum of
the four absolute gradients times $\Lambda$, apply Minkowski to its
integral, and use the Brownian maximal bound. This gives uniform
subgaussian tails also for the supremum of a gradient on such an
interval.

\subsection{The reference at zero slope}
Drive flat solutions from earlier and earlier times with the same
two-sided Brownian increments. At a fixed endpoint compare ages $b$
and $b'\in[b,2b]$, $b\ge2$. On the last half of the shorter time
interval their difference is caloric for its secants. The expected
mean square in a cylinder of radius $c\sqrt b$ is $O(\log(2+b))$ by
the height estimate. Interior H\"older regularity at neighboring
sites gives expected squared gradient discrepancy at most
$Cb^{-\alpha}\log(2+b)$. Summing the square roots over doublings,
including a final ratio between one and two, gives an $L^2$ limit
$\eta_e(t)$ with
\begin{equation}\label{stationary}
 \E|\nabla_e X_t-\eta_e(t)|^2\le C(1+t)^{-\alpha}\log(2+t)
\end{equation}
for the flat solution from zero. The estimate at bounded ages
follows from the uniform gradient bound.

Dyadic ages give a jointly measurable version by summability. On a
bounded time interval one may also take common remote start times.
The gradient equation passes to the limit in integrated $L^2$ on
every fixed bond, by \eqref{stationary} and Lipschitz continuity of
the forces. The integrated equation gives a continuous version.
The field has mean zero and is a translation-equivariant function of
the space-time increments. Indeed translating any finite list of
endpoints translates the corresponding flat approximants of the
same ages, and the $L^2$ limits are unique. Spatial translations
act ergodically already on the independent two-sided noises, hence
also on this field. The resulting law is stationary and ergodic
for the joint action of space and time translations.
No stationary absolute height is required.

For a pole at time $t$ the rates $d_e(u)=V_i''(\eta_e(t-u))$ are
thus stationary and ergodic in the space and lag variables. Here
$d$ is already in lag coordinates, so the row $p^d_z$ solves
$\partial_u p=\cL_{d(u)}p$ with no further reversal. The rates are
jointly measurable, symmetric and bounded above and below. In
particular all positive and inverse moment conditions hold. Apply
Andres, Chiarini and Slowik \cite[Assumptions 1.1--1.2 and Theorem
1.4]{ACS} to this counting-measure, variable-speed walk. Its limiting
Brownian covariance $2D$ is deterministic and positive definite.
Invariance under each axis reflection makes $D$ diagonal. The
compact-uniform local limit at a fixed deterministic pole, together
with \eqref{heat} for the tails and the constant-rate local limit,
gives
\begin{equation}\label{pole}
 \sup_{r^2\le u\le4r^2} r\,\norm{p^d_z(u)-p^D_u(\cdot-x)}_2
        \longrightarrow0
\end{equation}
in probability. Indeed on $|y-x|\le Mr$ the pointwise error is
$o(r^{-2})$, and the scaled squared tail is $O(e^{-cM})$.
The distribution of the error is independent of the pole. This
provides no quantitative rate for a list of selected endpoints.

\subsection{A higher integrability estimate away from the pole}
We give details for the discrete gain used in the stability proof.
For a uniformly elliptic heat kernel $P(u)$ from a point, fixed
$0<\gamma<1/4$ and some $p>2$ depending only on the ellipticity
bounds, we need
\begin{equation}\label{gain}
 \left(\int_{\gamma r^2}^{4r^2}\sum_y
             |\nabla P(u,y)|^p\,du\right)^{1/p}
        \le C_\gamma r^{-3+4/p},\qquad r\ge1 .
\end{equation}
This is the slab form of the parabolic higher integrability estimate
of \cite[Proposition 2.2]{AD}. Its direct proof below uses no
regularity of the coefficients in time.

Take $\kappa_0=(\lambda+\Lambda)/2$ and the causal operator
\[
 \mathcal T=\nabla(\partial_u-\kappa_0\Delta)^{-1}
                    \operatorname{div}
\]
on space-time vector fields on $\R\times\Z^2$. Here $\Delta$ is
the rate-one lattice Laplacian and divergence is minus the adjoint
of the forward gradient. Multiplying the forced heat equation by
the solution and integrating from the past gives
$\norm{\mathcal T}_{2\to2}\le1/\kappa_0$.

We verify boundedness on $L^4$. For the constant kernel $p_u$ of
$\kappa_0\Delta$, each spatial difference of order $j$ satisfies
\[
 |\nabla^j p_u(x)|\le C_{j,M}\ell^{-2-j}(1+|x|/\ell)^{-M},
 \qquad \ell=1+\sqrt u ,
\]
for every fixed integer $M>0$. For $u\ge1$ use Fourier inversion
with multiplier $\exp(-2\kappa_0u\sum_i(1-\cos\xi_i))$ on
$[-\pi,\pi]^2$. The difference factors vanish
to order $j$ at zero. Differentiating the Fourier integrand $k$
times gives an integral of absolute values at most
$C_{j,k}u^{(k-j-2)/2}$, by scaling $\xi$ by $\sqrt u$ near zero
and exponential decay off that neighborhood. Indeed derivatives
on a difference factor lower its order of vanishing by at most
one, and derivatives on the exponential cost at most $\sqrt u$
each after absorbing polynomial factors in the Gaussian.
Integration by parts in a largest coordinate gives the stated decay.
For $u<1$ the Poisson tail suffices. A time derivative adds two
spatial differences by the equation.

The kernel of $\mathcal T$ consists of second differences for
$u>0$ and vanishes for $u<0$. For translations of size at most $R$
in $\max(\sqrt{|u|},|x|_\infty)$, its integrated absolute translation
difference outside distance $10R$ is bounded independently of $R$.
On $|u|>4R^2$ sum the difference bounds in space and integrate
$C(R\ell^{-3}+R^2\ell^{-4})$ in positive time. In the remaining
strip integrate the spatial tails of each kernel separately, bounded
after translation by an integral of
$C\ell^{-2}(1+R/\ell)^{-4}$ through $5R^2$. Both integrals are
bounded, also for $R<1$ when the spatial translation is zero.
The adjoint has the same estimates.

For completeness decompose an integrable, square-integrable input
at height $a>0$ on maximal dyadic boxes with average absolute value
above $a$, using time length $4^k$ and spatial side $2^k$ for
$k\ge0$, single sites for $k<0$. The grids are nested with bounded
parent ratios. The selected boxes are disjoint with total volume
at most $\norm f_1/a$. Replacing $f$ on each by its mean gives a
good part of squared norm at most $Ca\norm f_1$, by differentiation
in time at individual sites and the parent bound. The bad parts have
zero mean on their boxes and total $L^1$ norm at most $2\norm f_1$.
Outside fixed large dilates subtract the kernel at a box center in
each bad integral. The translation bound gives total integrated
absolute output at most $C\norm f_1$. The dilates have volume at
most $C\norm f_1/a$, including at subunit scales. Chebyshev's
inequality and the $L^2$ bound prove the weak $(1,1)$ estimate,
also for the adjoint. Interpolating the adjoint to $4/3$ and
dualizing gives the claimed $L^4$ bound.

By interpolation from $2$ to $4$ choose $p>2$ close enough to two
that $\norm{\mathcal T}_{p\to p}(\Lambda-\lambda)/2<1$.
Ramp a time cutoff $\chi$ linearly from zero to one between
$\gamma r^2/2$ and $\gamma r^2$. Through time $4r^2$, Duhamel's
formula for the rates $c$ of $P$ gives
\[
 \nabla(\chi P)=\mathcal T((c-\kappa_0)\nabla(\chi P))
       +\nabla(\partial_u-\kappa_0\Delta)^{-1}(\chi' P).
\]
Truncate the inputs at $4r^2$ by causality. All norms on this
finite slab are finite by the mass bound. Absorb the first term
in $L^p$. The second costs at most $Cr\norm{\chi'P}_p$ by Young's
inequality and $\int_0^{4r^2}\norm{\nabla p_u}_1\,du\le Cr$.
By \eqref{heat}, $\norm{\chi'P}_p\le C_\gamma r^{-4+4/p}$.
This proves \eqref{gain}.

\subsection{Stability at the point of observation}
\begin{lemma}\label{lem:stability}
Use lag coordinates with the same starting point $x$ for two
elliptic arrays $c,d$. Let $r\to\infty$ and $r^2\le U'\le4r^2$.
If for every fixed $M$
\begin{equation}\label{average}
 r^{-4}\int_0^{U'}\sum_{|y-x|\le Mr}|c(u,y)-d(u,y)|^2\,du=o(1)
\end{equation}
with both positive-axis bonds included, then
$\sup_{r^2\le u\le U'}r\norm{p^c_z(u)-p^d_z(u)}_2=o(1)$.
\end{lemma}
\begin{proof}
Fix $0<\gamma<1/4$ and let $u_0=\gamma r^2$. At $u_0$ the
difference has mass zero, absolute mass at most two and absolute
first moment about $x$ at most $C(1+\sqrt\gamma r)$ by \eqref{heat}.
Propagate it by $c$ to $u\ge r^2$. A terminal test of unit $\ell^2$
norm, propagated backwards to $u_0$, is bounded by $C/r$ there
and on a surrounding cylinder in its direction of evolution, by
\eqref{heat} and Cauchy--Schwarz. Its oscillation from $x$ at $y$
is at most $Cr^{-1}(|y-x|/r)^\alpha$ by the interior estimate and
the supremum bound outside the cylinder. Subtracting the value at
$x$ shows that the propagated discrepancy has norm at most
$Cr^{-1}(\sqrt\gamma+1/r)^\alpha$.

The remainder starts at zero at $u_0$ and is forced by the divergence
of $(c-d)\nabla p^d_z$. Testing its equation with itself and absorbing
half the energy bounds its squared norm at all subsequent times by
\[
 C\int_{u_0}^{U'}\sum_e |c_e-d_e|^2|\nabla_e p^d_z|^2\,du .
\]
By \eqref{gain}, $r^3\nabla p^d_z$ has bounded $L^{2+\xi}$ norm
for $2+\xi=p$ in the measure $r^{-4}\sum_y du$ on this slab.
Thus the last display on $|y-x|\le Mr$ is bounded by $C_{\gamma,M}r^{-2}$ times
the left side of \eqref{average} raised to $\xi/(2+\xi)$, using
bounded coefficients. The exterior contributes at most
$C_\gamma r^{-2} e^{-c_\gamma M}$ by the annular energy estimate.
For fixed $\gamma$ take $r\to\infty$ and then $M\to\infty$ before
decreasing $\gamma$. In particular for prescribed accuracy one
can first fix the small initial fraction, then a sufficiently large
ball and finally a small enough mean error.
\end{proof}

\subsection{Uniformity on a ball of driver shifts}\label{sub:uniform}
Take at most $e^{C L}$ deterministic endpoints, possibly of arbitrarily
large age. At each use lags only up to the lesser of its age and
$e^{C L}$. We will use the following two choices of shift radius $R$
and lower lag cutoff $B_*$,
\begin{equation}\label{choices}
 (R,B_*)=(L^2,L^8)\quad\text{or}\quad
 (C_1L,L^2(\log L)^\nu),\qquad \nu>1,\quad C_1>0\ \text{fixed}.
\end{equation}

\begin{proposition}\label{prop:surface}
Outside probability $e^{-cR^2}$, over the given endpoints and
lags $u\ge B_*$ in range, simultaneously for every pair of shifts
of norms at most $R$,
\begin{equation}\label{unif}
 \sqrt u\,\norm{p^c_z(u)-p^D_u(\cdot-x)}_2=o(1)
\end{equation}
with deterministic error. The conductances $c$ are the actual secants
of the two shifted solutions.
\end{proposition}
\begin{proof}
Fix one endpoint and one lag band $[r^2,4r^2]$ truncated at the
available length $U'$, with $r^2\ge B_*/4$. Allow shifts of norm
$2R$. For $W=X^h-X$ on the associated cylinder in physical time,
subtract one constant value of $W$ there. On the doubled spatial
ball the centered supremum is at most
$S=C_M R\sqrt{\log(2+r)}$ by \eqref{osc}. Testing the difference
equation by this centered function times a squared cutoff equal
to one on the ball of radius $Mr$ gives
\begin{equation}\label{slopebound}
 r^{-4}\int_{t-U'}^t\sum_{|y-x|\le Mr}|\nabla W|^2\,ds
 \le C_M r^{-2}(S^2+SR)
 \le C'_M R^2\log(2+r)/r^2 .
\end{equation}
In fact the initial square costs $O_M(r^2 S^2)$, as do the cutoff
terms after absorbing half the energy, since the cutoff gradient
is $O_M(1/r)$. The source costs $O_M(r^2 SR)$ by Cauchy--Schwarz
in the cylinder. The final bound tends to zero for both choices
in \eqref{choices}, independently of absolute age.

For the unshifted solution the corresponding averaged squared error
relative to $\eta$ tends to zero in expectation by \eqref{stationary}.
Ages less than $r$ occupy at most $1/r$ of the normalized time
volume. The averaged square of $\eta$ has bounded expectation.
To compare the secants with $d$, discard the fraction where
$|\eta|>J_*$ or either shifted slope is more than $\tau$ from
$\eta$. The fraction is bounded by the respective averaged squares
divided by $J_*^2$ or $\tau^2$. Elsewhere use uniform continuity of
$V_i''$ on $[-J_*-1,J_*+1]$ with $\tau<1$. Choose $J_*$ large and
then $\tau$ small. Bounded curvature on the discarded part proves
\eqref{average} in probability for the supremum of the mean errors
over all pairs. This does not require uniform continuity at infinity.

Lemma~\ref{lem:stability} and \eqref{pole} now give, for this test,
a set of probability above $1/2$ on which \eqref{unif} holds for the
whole doubled ball. The estimates for each test are uniform in the
pole and allowed scale, so a common deterministic accuracy tending
to zero can be chosen by diagonalization. The event compares finite
solutions with deterministic kernels only. The auxiliary past used
in proving its probability bound has disappeared. One can test a
countable dense family of shifts and lags by continuity, truncating
the number of jumps in the bounded-rate kernel expansion.

Enlarge that set by $R$. Every further pair in the $R$-ball has
already been covered at the original base point by the triangle
inequality. The failure bound per test is $e^{-R^2/2}$. Only now
sum over the endpoints and $O(L)$ dyadic scales. This proves the
proposition.
\end{proof}

In particular, if an event $E$ satisfies $\Prob(E)\ge e^{-C L^3}$,
the first choice bounds the conditional probability of row failure
by $\exp(CL^3-cL^4)$. More generally, for any law $P'$ with
relative entropy $O(L^3)$ with respect to the driving law $P$, its
probability $q$ of that failure satisfies
\[
 H(P'\mid P)\ge q cL^4-\log 2 .
\]
Indeed apply Jensen's inequality to the density on the failure
event and its complement, and bound binary entropy by $\log 2$.
Thus $q=o(1)$ even if the changed law selects the receivers from
the given list. For the second choice we only require a typical
set from which to enlarge. At no point will we sum over a number
of scales growing with $\log w$ when $w\gg T$.

\section{Surface extremes and persistence from zero}\label{sec:ray}

We verify the common estimate also on a moving trace. For fixed
$v\in\R^2$ let $x(t)=\lfloor v\sqrt t\rfloor$ coordinatewise,
$Z(t)=X_t(x(t))$, $|v|_D^2=v^\top D^{-1}v$, and
\begin{equation}\label{kv}
 K_v(r)=g\int_{e^{|r|}-1}^{e^{|r|}+1}
  \exp\left(-\frac{(e^{|r|/2}-1)^2 |v|_D^2}{4u}\right)\frac{du}{u},
 \qquad A_v=\int_\R K_v(r)\,dr .
\end{equation}
In particular $K_0=K$.
\begin{proposition}\label{prop:ray}
For the surface \eqref{surface}, the negative log probability of
$Z(t)>0$ throughout $[1,T]$ is asymptotic to $m^2 L^3/(6A_v)$.
The same equivalent holds at integer times. Its coefficient increases
strictly with $|v|_D$.
\end{proposition}

\begin{proof}
Use the first choice in Proposition~\ref{prop:surface} at integer
times $n$ and every site visited in $[n,n+1]$, a bounded number for
fixed $v$. The bound extends to real endpoints on the trace above
lag $2L^8$. For two terminal times within one unit use the column
at the same physical noise time as in \eqref{osc}. The entrywise
difference is $O(u^{-1-\alpha/2})$ for large lag $u$, and the
$\ell^1$ difference at most two. This gives $o(u^{-1/2})$ in
$\ell^2$ both for the secant kernel and for $p^D$. One can use the
earlier integer terminal time. Thus time rounding introduces no
requirement on a rate in \eqref{unif}.

Define the Gaussian field $G_t(x)$ as the linear solution driven by
the same noise, with axis rates $D_{ii}$ and amplitude $\sqrt2$.
Let $Q_{t,x}$ be its deterministic row from \eqref{surfrow}. Then
\begin{align}
 \ip{Q_{t,x}}{Q_{t',x'}}&=\int_{|t-t'|}^{t+t'}p^D_u(x-x')\,du ,
                                                        \label{covs}\\
 p^D_u(y)&=\frac gu\exp\left(-\frac{|y|_D^2}{4u}\right)+O(u^{-2}),
                      \qquad u\ge1 .                    \label{fourier}
\end{align}
Convolution and the change from noise time to the sum of the two
lags give the first formula, with the noise factor two canceled.
For the second, the Fourier symbol of the negative generator is
$2\sum D_{ii}(1-\cos\xi_i)=\xi^\top D\xi+O(|\xi|^4)$ and has a gap
off any neighborhood of zero. The replacement error in the inversion
integral is bounded by
$C u\int_{\R^2}|\xi|^4 e^{-cu|\xi|^2}\,d\xi+Ce^{-cu}$, uniformly in
$y$. In particular $\var G_t(x)=g\log t+O(1)$ for $t\ge1$.

On the good set of Proposition~\ref{prop:surface}, the integrated
squared row error through $T$ is $O(\log L)+o(L)=o(L)$. Use mass
and \eqref{heat} through $2L^8$, then \eqref{unif}. At each
specified integer endpoint, intersect the good set with
$|X_t(x)-G_t(x)|\le C\sqrt L$, retaining probability above $1/2$
for large $C$ by the separate subgaussian bounds. Within radius
$B\sqrt L$ this residual stays $o(L)$ by \eqref{surfrow} and
linearity of $G$, for fixed $B$. Choose $B$ large enough for the
union over the list. Unit-interval fluctuations of both solutions
on the listed sites are $\Op(\sqrt L)$ by the earlier moment
estimate. Thus
\[
 \sup_{1\le t\le T}|Z(t)-G_t(x(t))|=\op(L).
\]
This use of a radius of order $\sqrt L$ is specific to the free
extremes. Multiplying the same row error by $L^{3/2}$ would be
insufficient for \eqref{need}.

In a log band $[k,k+1]$, the variances of the integer readings are
$gk+O(1)$. The covariance bound from \eqref{covs} with
$p^D_u(y)\le p^D_u(0)$ gives \eqref{dist} there, also across a cell
of log width $\delta$ starting at any real $k$. Such a cell contains
$\asymp e^k\delta$ consecutive integers for $k\ge\theta L$.
Section~\ref{sub:tree} gives both signed extremes there. For the
global upper bound use the threshold $m k+\epsilon L$ in integer
log bands $k=0,\ldots,\lfloor L\rfloor$ and a union bound on the
listed sites. The Gaussian exponent is at least $k+c_\epsilon L$
since $(mk+\epsilon L)^2/(2gk+C)\ge k+c_\epsilon L$ for large $L$.
The unit oscillations and residual estimate give the required free
bounds, including the separate limits of the maxima in
\eqref{common} by taking the last cell.

For the row products, abbreviate $Q_{e^s,x(e^s)}$ by $Q_s$ in
Lemma~\ref{lem:late}. By \eqref{covs}--\eqref{fourier} their
separated limit is \eqref{kv}, since the error in the rescaled
spatial displacement from rounding is $O(e^{-\min(s,s')/2})$.
For $t<t'$ set $d'=t'-t$. Replacing either secant row at fixed
separated log ages by its comparison costs at most
\[
 O(L^8/d')+
 o(1)\int_0^t \frac{du}{\sqrt{u(u+d')}}=o(1)
\]
in the product, using mass and the later supremum through lag
$2L^8$ of the earlier row, then \eqref{unif}. Here the smaller
age is at least $e^{-M}S_0$. At all gaps, the same mass and
supremum bounds give $C\log(1+t/(1+d'))$, at most $C J(s-s')$
and $O(1+L)$. All products are nonnegative. This verifies
\eqref{response}--\eqref{separated}.

For necessity use $z=0$ in Lemma~\ref{lem:late}. For any
$c<m^2/(6A_v)$, choose $\theta$ sufficiently small. No shift of
norm at most $\sqrt{2cL^3}$ from the typical set can give success
at every integer time. Gaussian enlargement gives $C_T(0)\ge cL^3$
for the trace. This bound also holds with continuous tests.

For sufficiency supplement \eqref{lift} with early inputs. For
each dyadic $n$ from $1$ through $S_0$ put density $B\log L/n$
on $[n/4,n/2]$ and on the ball of radius $C_v\sqrt n$ around zero.
For every $n\le t\le2n$ the backward row from $x(t)$ captures at
least half its probability there at each source time by \eqref{heat}
if $C_v$ is large. The rise is at least $cB\log L$.
The free absolute supremum through $S_0$ is $O(\log L)$ with
probability tending to one, by the height and unit-interval
tails and a polynomial count. Take $B$ large. The time slabs have
disjoint interiors and the added squared norm is $O((\log L)^3)$.
Both inputs are nonnegative, so comparison preserves the separate
lower bounds, and the cross term is $o(L^3)$ by Cauchy--Schwarz.
Now \eqref{CM}, \eqref{suff} and $\epsilon\downarrow0$ give the
upper bound on cost. The integrand in \eqref{kv} is strictly
decreasing in $|v|_D$ for $r\ne0$, which proves the last assertion.
\end{proof}

\section{The particle response at singular gaps}\label{sec:particle}
We develop the corresponding estimates from \eqref{dyson}. A
lower bound on jump rates will suffice for rough smoothing. For
the sharp limit we will also need control of motion over short
intervals, since the jump rates for a close pair can be arbitrarily
large.

\subsection{The chamber and the two linear equations}
On the ordered chamber $X_0<\cdots<X_{N-1}<X_0+N$ put
$V=\sum_{i<j}\log\sin(\pi(X_j-X_i)/N)$. The drift is
$(\beta/2)\nabla V$ and $\Delta V+|\nabla V|^2=-C_N$.
Indeed $e^V$ is proportional on the chamber to the determinant
of the exponentials with frequencies
$2\pi(k-(N-1)/2)/N$, $0\le k<N$, by Vandermonde factorization.
Every term in the determinant has the same Laplace eigenvalue.
Up to the maximal lifetime, It\^o's formula gives
\[
 V(t)+C_Nt/2=V(0)+M_t+\tfrac{\beta-1}{2}\langle M\rangle_t,\qquad
 d\langle M\rangle_t=|\nabla V|^2\,dt .
\]
At a finite lifetime the minimum gap would have to tend to zero.
The center stays bounded on compact time intervals by antisymmetry,
the diameter is at most $N$, and returns to a compact subset of the
chamber arbitrarily close to the lifetime would permit local continuation
by uniform continuity of the driver. Thus $V$ would tend to $-\infty$.
Finite bracket gives a finite martingale limit, and infinite bracket
gives infinite positive limsup by Brownian time change. Both are
impossible, including for $\beta=1$. The local strong solution
therefore exists globally.

Write $d(i,j)$ for cyclic label distance, and
\begin{equation}\label{rates}
 c_{ij}(X)=\frac{\beta}{2}\left(\frac{\pi}{N}\right)^2
           \csc^2\frac{\pi(X_i-X_j)}N,\qquad
 \cL_c v(i)=\sum_{j\ne i}c_{ij}(v_j-v_i).
\end{equation}
Between any two collision-free solutions the drift difference equals
$\cL_c$ applied to their difference, with the rates in \eqref{rates}
averaged on the straight segment of configurations. That segment
stays in the chamber. The evolution is doubly stochastic, by symmetry
and positivity, hence contractive in supremum and Euclidean norms.
For a common start,
\begin{equation}\label{contract}
 \norm{U^h(t)-U^k(t)}_2\le\sqrt t\,\norm{h-k}_{[0,t]} .
\end{equation}
Nonnegative input differences preserve order coordinatewise.

To identify the sharp response, differentiate instead at one driver.
Collision-free drivers on a fixed closed interval form an open set
by local continuous dependence after subtracting the driver. There
the solution is differentiable along shifts by the ordinary variational
equation. At $(t,i)$ the derivative is represented by
\begin{equation}\label{ptrow}
 R_{t,i}(s,j)=\ind_{0\le s<t}\,p(t-s,j),\qquad
 \partial_u p=\cL_{c(X(t-u))}p,\quad p(0)=\delta_i .
\end{equation}
Here the rates are evaluated on a single actual path. A label average
uses its probability vector as initial data. Integrating this
derivative along the common driver segment from $B+k$ to $B+h$
means using the identity
\begin{equation}\label{segment}
 U_i^h(t)-U_i^k(t)
   =\int_0^1\ip{R^{\,k+v(h-k)}_{t,i}}{h-k}\,dv .
\end{equation}
In particular the right side uses the gaps of the trajectory
at parameter $v$. A gap open on one such trajectory need not
be open on another. We will not use a sharp kernel estimate
for the configuration averages in \eqref{contract}.

We specify the last assertion for shifts selected after observing
$B$. Take a countable dense rational vector space of shifts,
including restrictions at any required deterministic cuts. Almost
surely all its endpoints and almost every parameter on each of its
countably many segments are collision-free, by Cameron--Martin
and Fubini. By \eqref{contract} the displacements on the dense
space extend Lipschitz continuously to all shifts, uniformly in time
on a fixed horizon. They agree with actual solutions at collision-free
endpoints by local continuity. Along each listed segment the extension
is absolutely continuous. At each noncolliding parameter it agrees
in a neighborhood with the differentiable solution, so
\eqref{ptrow} identifies its derivative almost everywhere. This proves
\eqref{segment} on the listed segments.
Uniform inequalities for differences and for finite lists of weighted
differences pass by density, using an arbitrarily small radius slack
if necessary. In particular we can integrate the bound on the
weighted norm of the vector of readings before taking limits of the
endpoints. No convergence of derivative rows at a colliding
parameter is required. The same convention applies to a restarted
equation on the later increments. We never need simultaneous noncollision at all
anticipating shifts. For bounds on event probabilities we may always
restrict successful endpoints to the full-measure set of
collision-free paths.

\subsection{Smoothing and control of the displacements}\label{sub:rigid}
Suppose the absolute displacements are bounded by $D_0\ge1$,
$D_0=o(N)$. With $d=d(i,j)$ and crystal rates $c^0$ at $X_i=i$,
\begin{equation}\label{floor}
 c_{ij}\ge c(d+D_0)^{-2},\qquad
 |c_{ij}-c^0_{ij}|\le C D_0/d^3\quad(d\ge8D_0).
\end{equation}
The first bound uses physical arc length at most $d+2D_0$, and
the second follows by differentiation away from the poles. They
also hold for configuration averages with the same displacement
bound. For a probability solution let
\[
 y(u)=\norm{p(u)}_2^2,\qquad
 \cE_c(p)=\sum_{i<j}c_{ij}(p_i-p_j)^2,\qquad y'=-2\cE_c(p).
\]
When $y\ge C/N$ take
$l=\max(\lceil 4/y\rceil,\lceil D_0\rceil)\le N/4$ for large $C,N$.
Since the total mass is one,
\[
 \sum_i\sum_{0<d(i,j)\le l}(p_i-p_j)^2
 \ge 2ly-2\sum_{i,j}p_i p_j=2ly-2\ge ly .
\]
Here we kept only the $p_i^2$ terms and bounded the cross terms
by the unrestricted sum. Each rate used is at least $c/l^2$,
so $-y'\ge cy/l\ge c'\min(y^2,y/D_0)$.
If $y$ has fallen below $1/D_0$ by half time, integrate the quadratic
inequality thereafter up to the finite-size floor. Otherwise use
exponential decay through half time. This yields for $0<u\le t\le N$
\begin{align}
 y(u)&\le C\big(N^{-1}+u^{-1}+y(0)e^{-cu/D_0}\big),\label{decay}\\
 \int_0^t y(u)\,du&\le C\big(1+\log(1+t)+D_0 y(0)\big).\label{integrated}
\end{align}
Use $y\le1$ below lag one. Applying \eqref{decay} from opposite
ends and splitting at half time gives a point-kernel supremum bound
$C/u$ for $u\ge C D_0\log(2+D_0)$.

We next justify such a displacement bound on whole balls. Either
weak sign of $U_i(t)$ has probability at least $1/2$ by reflection
about $i$ and relabeling. On a time mesh of width $N^{-6}$ through
$T$, simultaneously for all labels, there are shifts of norm at most
$r_0=B\sqrt L$ from a typical base driver reaching each sign at
each mesh point, with collision-free endpoints. Indeed enlarge the
two sign sets separately and take a union bound over polynomially
many tests in $N$, with $B$ large depending on $a$. The witnesses
can differ for each test.

For time interpolation suppose at a starting time $|U_i|\le D_0$
everywhere. Mix the positions with the integers in proportion
$\lambda_0=1/(1000D_0)$, moving each by at most $1/1000$ and
creating gaps at least $\lambda_0$. Add the actual driver increments
and a common upper or lower translation
\[
 \pm\big(2/1000+C\lambda_0^{-1}\log N\,u\big)
\]
at elapsed time $u$. While each increment has absolute value at
most $\lambda_0/8$, every barrier gap is at least $\lambda_0/2$.
The sum of the absolute drift terms is at most
$C'\lambda_0^{-1}\log N$ by the harmonic sum over distances.
With $C>C'$ these are barriers by cooperative comparison, or by
testing the first contact after subtracting the driver. Motion
is less than $1/20$ if the speed times the duration is at most
$1/100$.

On the fine mesh the Brownian oscillations are at most $N^{-2}$
with high probability by reflection and a union bound. Shifts of norm
at most $L^2$ add at most $L^2 N^{-3}$. At mesh points the sign
witnesses and \eqref{contract} give a bound $2L^2\sqrt T=o(N)$
over the ball. The barriers give $o(N)$ throughout. Now let $D_r$
be one plus the supremum of absolute displacement over times, labels
and shifts of norm at most $r$, $r_0\le r\le L^2$, on this base.
At a mesh point where the displacement under a shift is positive,
compare it to the witness with nonpositive displacement, and
conversely. Both endpoints have displacement bounded by $D_r$
on the whole interval, hence so do the interpolated configurations.
Apply \eqref{integrated} to the row for their configuration secants,
with $y(0)=1$, and pair with the input difference of norm at most
$2r$. The interpolation in time costs less than $1/20$. We get
\begin{equation}\label{rigid}
 D_r\le 2+Cr\sqrt{1+L+D_r},\qquad D_r\le C'(L+r^2).
\end{equation}
Here and below suprema over the ball may first be taken on the
dense set described after \eqref{ptrow}. In particular the bounds
are $O(L)$ at radius $B\sqrt L$ and $O(L^4)$ at radius $L^2$.

Throughout the larger ball we may henceforth impose displacement
at most $L^5$ and motion at most $1/20$ for time differences at
most $2L^{-30}$. Indeed the Brownian oscillations on overlapping
intervals of length $4L^{-30}$ are at most $L^{-10}$ except with
probability $e^{O(L)-cL^{10}}$. The shifts add $O(L^{-13})$, so
the same barriers apply starting anywhere. The larger ball alone
can be controlled outside probability $e^{-cL^4}$ by using sign
witnesses of radius $L^2$ in the fine-mesh argument. Indeed, that
mesh contributes at most $C N^{7+a}(e^{-L^4/2}+e^{-cN^2})$ to
the failure probability, including the Brownian oscillation test.
The smaller ball bound is needed only at ordinary probability.

\subsection{Tests that move with open gaps}\label{sub:moving}
A smooth function of the rescaled label changes by $O(1/R)$ across
one edge. Even that small difference may have unbounded energy
if the physical gap closes. We use a test constant across every
such edge and estimate the extra time derivative this creates.
We give the deterministic estimate in a form usable twice.
Assume displacements at most $D_0\le b^5$ and motion at most $1/20$
over time differences at most $2\Delta$, $\Delta=b^{-30}$, where
$b\to\infty$. Use $b=L$ first. Let $b^{200}\le R=o(N)$ and take
a lag interval of length at most $R$ within the evolution in
\eqref{ptrow}. Center the cyclic labels at the starting label $i_0$
and use centered representatives. For
$f\in C_c^\infty(\R)$ write $f_i=f((i-i_0)/R)$. We will show,
uniformly for $0\le v\le R$ within the available interval,
\begin{align}
 \ip{p(v)-p(0)}{f}
 &=\int_0^v\ip{p(u)}{\cL_{c^0}f}\,du+\mathrm{Err},\label{weak}\\
 |\mathrm{Err}|&\le C_f\bigg[
 \left(D_0R^{-1/4}+\frac{D_0^{3/2}}{\Delta\sqrt R}\right)
        \big(\sqrt{D_0}+\log(2+R)\big)
       +\frac{1+D_0}{\sqrt R}\bigg]=o(1).\label{weakerror}
\end{align}
First, by dissipation and \eqref{decay},
\begin{equation}\label{rootsum}
 \int_0^v\sqrt{\cE_c(p(u))}\,du
       \le C\big(\sqrt{D_0}+\log(2+R)\big).
\end{equation}
On $[u,2u]$ the integral is at most $\sqrt{u y(u)/2}$. Below
one use $y\le1$. Above one sum dyadically, with the exponential
part bounded by $C\sqrt{D_0}$ by geometric summation up to $D_0$
and exponential decay beyond it.

At each mesh lag $k\Delta$ mark every gap at least $1/2$.
Every run of $\lceil8D_0\rceil$ gaps contains a mark by summing
the gaps and using the displacement bound. Each mark stays at least
$1/4$ wide at neighboring lags within $\Delta$. Let $P_k$ be
orthogonal averaging on blocks cut at these marks. Interpolate
$P_k f$ linearly in time to get a test $F(u)$, extending the
configurations constantly at the end if needed. Then
\[
 \norm{F-f}_\infty\le C_f D_0/R,\qquad
 \norm{P_k f-f}_2\le C_f D_0/\sqrt R .
\]
For either relevant projection at a given lag,
$\norm{(1-P_k)p}_2^2\le CD_0\cE_c(p)$. To see this even for
very short blocks, cover the labels by overlapping intervals of
length comparable to $20D_0$ with bounded multiplicity, so each
block lies within one interval. Assign each block to such an
interval. Its squared deviations from its own mean are no larger
than those from that interval's mean. Sum over the assigned blocks
and use the pairwise variance identity on the whole interval,
where the rates are at least $c/D_0^2$. This proves the bound.
On the interval from $k\Delta$ to $(k+1)\Delta$,
\[
 \Delta\ip{p}{F'}=
 \ip{(1-P_{k+1})p}{P_{k+1}f-f}-
 \ip{(1-P_k)p}{P_k f-f}
\]
by orthogonality to block constants. Applying the two bounds gives
\begin{equation}\label{movingcost}
 |\ip{p}{F'}|\le C_f D_0^{3/2}\sqrt{\cE_c(p)}/(\Delta\sqrt R).
\end{equation}

Set $l=\lfloor\sqrt R\rfloor$. The short part of the energy of
the test satisfies
\begin{equation}\label{shortenergy}
 \sum_{\substack{i<j\\ d(i,j)\le l}}c_{ij}(F_i-F_j)^2
       \le C_f(D_0^3+l)/R\le C_f' D_0^2 l/R .
\end{equation}
For either projection and $d\le10D_0$, a nonzero difference crosses
a marked gap on the short label arc. Its physical length lies between
$1/4$ and $12D_0$, so the rate is bounded independently of all
other gaps. The difference is $O_f(D_0/R)$. For $10D_0<d\le l$
use $C/d^2$ and $O_f(d/R)$. There are $O_f(R)$ relevant pairs
per distance. Convexity gives the bound during interpolation.

With $p,F$ evaluated at the current lag, summation by parts gives
\[
 \frac{d}{du}\ip{p}{F}
 =\ip{p}{F'}-\sum_{i<j} c_{ij}(p_i-p_j)(F_i-F_j)
\]
off the mesh points. The short part of
the generator pairing is bounded by the square root of
\eqref{shortenergy} times $\sqrt{\cE_c(p)}$. Together with
\eqref{movingcost} and \eqref{rootsum} this gives the first term
in \eqref{weakerror}. On $d>l$, replacing $F$ by $f$ costs
$O_f(D_0/l)$ after integration, by unit mass and the tail rate
sum $C/l$. Replacing the rates costs the same by
\[
 R\sum_{d>l}\frac{CD_0}{d^3}\frac{C_f d}{R}\le C_f'D_0/l.
\]
Restoring the short part of the crystal generator costs $O_f(l/R)$
by pairing opposite distances and using the second difference
bound $C_f d^2/R^2$. The endpoint loss is $O_f(D_0/R)$. This proves
\eqref{weak}--\eqref{weakerror}. For example, at $R=b^{200}$
the two factors multiplying $\sqrt{D_0}+\log(2+R)$ are at most
$b^{-45}$ and $b^{-125/2}$, respectively. The powers of $R$
continue to dominate the logarithm at larger scales.
The only upper estimate used at
microscopic distances was on edges crossing an actual open gap.

\subsection{The long-lag limit in row norm}\label{sub:cauchy}
Let $\kappa=\beta\pi/2$,
$q_u=e^{u\cL_{c^0}}\delta_0$ and
$k_v(x)=\kappa v/[\pi(x^2+\kappa^2v^2)]$ for $v>0$.
With the preceding global hypotheses and $b=L$, we claim
\begin{equation}\label{strong}
 \sup_{L^{200}\le u\le t\le T}
   \sqrt u\,\norm{p(u)-q_u(\cdot-i_0)}_2=o(1)
\end{equation}
uniformly for the point sources of \eqref{ptrow} and all allowed
paths. Only the derivative equation is involved.

For any sequence $R$ of lags in this range,
$R\cL_{c^0} f$ converges uniformly on the rescaled circle to the
restriction of
\[
 \mathcal D f(x)=\frac{\beta}{2}\int_0^\infty
          \frac{f(x+y)+f(x-y)-2f(x)}{y^2}\,dy .
\]
Indeed on $\epsilon R\le d\le MR$ this is a Riemann sum since
$R/N\to0$. The small and large distances cost $O_f(\epsilon+1/M)$
by second differences and the summable tail. The compact support
keeps the nonzero middle terms away from the seam. The multiplier
is $-\kappa|\xi|$, by
$\int_0^\infty(1-\cos u)u^{-2}\,du=\pi/2$.

Push $p(Rv)$ to the rescaled line for $0\le v\le1$. Pairings with
each fixed test are equicontinuous up to a uniform $o(1)$ by
\eqref{weak}, by subtracting the identities at two times.
For a cutoff $0\le f\le1$ supported on $[-1,1]$ and equal to one
near zero, $\mathcal D(f(\cdot/M))$ has supremum norm at most
$C_f/M$ by scaling. Since $p(0)=\delta_{i_0}$, the limsup of the
mass outside $[-M,M]$, uniformly in $v$, is at most $C_f/M$.
This proves tightness. Extract on a countable dense test
family and use uniform generator convergence and tightness in
\eqref{weak}. Every limit solves the weak equation with generator
$\mathcal D$ and initial mass $\delta_0$. Use complex exponentials
times expanding cutoffs as tests. Their generators are bounded
uniformly by the supremum and second derivative bounds, and
converge pointwise to $-\kappa|\xi|e^{i\xi x}$. Each characteristic
function therefore solves the scalar equation with solution
$e^{-v\kappa|\xi|}$. This proves weak convergence to $k_v(x)\,dx$
for $v>0$, also along varying $v$ with positive limit.

To pass to row norms, use densities equal to $Rp_j(Rv)$ on bins
of length $1/R$, zero off the rescaled circle. They are uniformly
bounded for $v\ge1/2$ by the supremum estimate after \eqref{integrated}.
For $0<\gamma<1/4$, choose
$v_R\in[1-\gamma,1-\gamma/2]$ with
$\cE_c(p(Rv_R))\le C/(\gamma R^2)$ by \eqref{decay} and dissipation.
In fact the integral of the energy over that physical lag interval
is at most $y(R(1-\gamma))/2\le C/R$.
Take a subsequence with $v_R\to v_*$. Project the densities on
a compact interval onto averages over subintervals of lengths
between $\epsilon$ and $2\epsilon$, rounding to whole bins.
For a resulting block $I$ of labels, with mean $\bar p_I$, the
squared error on its bins is exactly
\[
 R\sum_{i\in I}(p_i-\bar p_I)^2
   =\frac{R}{|I|}\sum_{\substack{i,j\in I\\i<j}}(p_i-p_j)^2 .
\]
Since $D_0=o(\epsilon R)$ for fixed $\epsilon$, all these rates
are at least $c/(\epsilon R)^2$. Summing bounds the error by
\[
 C R(\epsilon R)\cE_c(p(Rv_R))\le C\epsilon/\gamma .
\]
The finitely many averages converge by weak convergence since
the limiting law has no atoms and rounding moves endpoints by
$O(1/R)$. The tails have small squared norm by tightness and the
uniform supremum. On the compact interval the averages of $k_{v_*}$
converge to it in $L^2$ as $\epsilon\downarrow0$. These three
estimates give strong convergence at the chosen slices. The squared
norm at $v=1$ is no larger than at
$v_R$, hence has limsup at most $\norm{k_{1-\gamma}}_2^2$.
Let $\gamma\downarrow0$. Weak convergence against compact tests
and bounded $L^2$ norms give weak $L^2$ convergence at one, so the
matching norm bound implies strong convergence. Apply this also
to the crystal, viewed as a constant configuration. The squared
distance of the two densities at $v=1$ is precisely
$R\norm{p(R)-q_R(\cdot-i_0)}_2^2$. Since the sequence of paths
and endpoints was arbitrary, \eqref{strong} follows.

\subsection{The Gaussian comparison and a single label}\label{sub:block}
The mode $j\mapsto e^{2\pi i k j/N}$, $0\le k<N$, has eigenvalue
for the negative crystal generator given by
\[
 \lambda_k
 =\beta(\pi/N)^2\sum_{d=1}^{N-1}
             \frac{\sin^2(\pi k d/N)}{\sin^2(\pi d/N)}
 =\beta(\pi/N)^2 k(N-k).
\]
Indeed the ratio is $|\sum_{j=0}^{k-1}e^{2\pi i j d/N}|^2$.
Summing this square over all residues $d$ gives $Nk$ by
orthogonality, and the missing zero term is $k^2$.
For $1\le u\le N$ this gives
\begin{equation}\label{crystalkernel}
 q_u(0)=\frac{1}{\pi\kappa u}+O(u^{-2}+N^{-1}).
\end{equation}
In centered frequencies $\xi=2\pi k/N$ the symbol is
$\kappa|\xi|+O(|\xi|^2)$ and bounded below by $c|\xi|$.
Replacing it by $\kappa|\xi|$ costs at most
$C N^{-1}\sum_\xi u|\xi|^2e^{-cu|\xi|}=O(u^{-2})$.
The Riemann sum for $e^{-\kappa u|\xi|}$ differs from the integral
divided by $2\pi$ by $O(N^{-1})$ by monotonicity on each half,
and the discarded continuum tail is exponentially small.

Write $Q_{t,i}$ for the crystal row of \eqref{ptrow} and
$G_i(t)=\int Q_{t,i}\,dB$ for the pathwise linear solution.
Convolution gives
\begin{equation}\label{tagcov}
 \ip{Q_{t,0}}{Q_{t',0}}=\frac12\int_{|t-t'|}^{t+t'} q_u(0)\,du .
\end{equation}
The factor $1/2$ remains with standard Brownian noise. Thus
$g=1/(2\pi\kappa)$, and the variance is $g\log t+O(1)$ through
any fixed multiple of $T$ for $t\ge1$.

We need the following free comparison,
\begin{equation}\label{freeparticle}
 \max_{1\le n\le\lfloor T\rfloor}|U_0(n)-G_0(n)|=\op(L).
\end{equation}
For a single point, \eqref{integrated} at $D_0=O(L)$ permits
squared row error of order $L$ at short lags. Instead average
separately over the labels $1-M,\ldots,0$ and $0,\ldots,M-1$,
where $M=\lceil\sqrt L\rceil$. On a ball of radius $B\sqrt L$,
\eqref{rigid} gives $D_0=O_B(L)$ for fixed sufficiently large $B$.
With $y(0)=1/M$, the squared row norm on lags through $L^{200}$
is $O_B(1+\log L+L/M)=o(L)$, also for the crystal.
For a block $I$, on larger lags use the same configuration path
for all labels at each parameter of \eqref{segment}. If the error
in \eqref{strong} is bounded by $\varepsilon_L\to0$, the squared
norm of the averaged row difference there is at most
\[
 \int_{L^{200}}^{t}
   \left(\frac{1}{M}\sum_{i\in I}\frac{\varepsilon_L}{\sqrt u}\right)^2du
 \le \varepsilon_L^2 L
\]
when $t\ge L^{200}$, and zero otherwise. Pairing these two lag
pieces with a shift of norm $B\sqrt L$ shows that each block
average of $U-G$ changes by $o(L)$ throughout the ball.

Each block residual has a symmetric law by simultaneous reflection
and relabeling about the block midpoint, using the same reflected
noises in the linear equation. Enlarging its two sign sets gives
witnesses of both signs within this ball of a typical driver,
simultaneously for all integer times and both blocks by the union
bound. Thus the free block residuals are uniformly $\op(L)$.
By Fourier expansion,
\[
 \var(G_j(t)-G_0(t))\le
 \frac CN\sum_{\xi\ne0}\frac{\min(1,j^2\xi^2)}{|\xi|}
 \le C'\log(2+|j|).
\]
Thus even the largest absolute difference for $|j|<M$ at the
integer times is $\Op(\sqrt{L\log L})$ by a Gaussian union bound.
Order gives
\[
 M^{-1}\sum_{j=1-M}^0 U_j-M\le U_0
 \le M^{-1}\sum_{j=0}^{M-1} U_j+M .
\]
Since $M=o(L)$, this proves \eqref{freeparticle}.

Equations \eqref{crystalkernel}--\eqref{tagcov} imply \eqref{dist}
on the same late cells as for the surface. Section~\ref{sub:tree},
the unit log band union bound and \eqref{freeparticle} give
\eqref{dips}, the global upper bound and the separate free maxima
in \eqref{common} for $U_0$.

We now return to the fixed log extension $M$ of
Section~\ref{sub:fresh}. On the larger ball of radius $L^2$,
\eqref{integrated} and \eqref{rigid} bound all squared row norms
by $CL^4$. At log separation at least $\delta$ and ages at least
$e^{-M}S_0$, the time difference $d'$ is at least $c_M L^{292}$.
Thus the later supremum bound $C/(u+d')$ yields $CJ(s-s')$
for products by integration against the earlier mass.
For separation in $[\eta,M]$ in absolute value, the replacement
cost in a product is bounded by
\[
 O(L^{200}/d')+
 o(1)\int_0^{t\wedge t'}\frac{du}{\sqrt{u(u+d')}}=o(1)
\]
using \eqref{strong}. Indeed on the short part even the later
lag exceeds $L^{200}$, and the earlier row has unit mass.
On the rest both row norms are bounded by a constant times the
inverse square root of their respective lags. For the crystal,
\eqref{crystalkernel}--\eqref{tagcov} give
\[
 g\log\frac{t+t'}{|t-t'|}+O\big((d')^{-1}+e^M T/N\big)
 = K(s-s')+o(1),
\]
since $e^M T=o(N)$. Products with comparison
sources past $T$ require only the deterministic crystal evolution.
This proves all row conditions of Lemma~\ref{lem:late}, integrated
along the same driver segment before passing to limits. In particular
we can apply \eqref{need} with $z=0$ even if all integer readings
are only required to exceed $-1$. For each $c<\Phi(0)$, $c>0$,
choose $\theta$ small and enlarge the typical set by $\sqrt{2cL^3}$.
This excludes that event and bounds its probability by $e^{-cL^3}$.
Conversely \eqref{lift} raises every reading from $S_0$ onwards
above one with high probability, at action at most
$(\Phi(0)+O(\epsilon)+o(1))L^3$.

\section{The beginning of the particle record}\label{sec:early}
We work under the original uncentered law. Two estimates are needed.
We first bound the probability of clearing
$\gamma_N=N^{-(1-a)/4}$ from below at a single date. By association
we can afford a constant cost per date through $t_0=L^{17/6}=o(L^3)$.
That argument would be too expensive up to $S_0=L^{300}$. A local
version of the moving tests will cover the interval between the
two cutoffs.

\subsection{A single early reading and positive association}
For integer $1\le t\le T$ consider the terminal triple event
\[
 |U_j(t)|\le\gamma_N\quad(j=-1,0,1).
\]
We show its probability is $o(1)$ uniformly in $t$. On the original
high probability set from \eqref{rigid}, we can use the loose bound
$\sup|U|\le C L^2$. An arc of length $r$ then contains at most
$C(r+L^2)$ particles by comparing its lifted endpoints with the
initial labels. Fix a nonnegative smooth bump supported in
$(-1/2,1/2)$, zero near zero and equal to one on
$1/5\le|x|\le1/3$. Periodize it with period $N$ and call it $f$.
The sum $S(t)=\sum_i f(X_i(t))$ vanishes on the triple event by
order, including across the seam.

Let $M$ be the martingale part of $S$. The bracket rate
$\sum_i f'(X_i)^2$ and the drift term $\tfrac12\sum_i f''(X_i)$
are both $O(L^2)$ on this set. The remaining drift is
\[
 \frac{\beta\pi}{2N}\sum_{i<j}
 (f'(X_i)-f'(X_j))\cot\frac{\pi(X_i-X_j)}N .
\]
At circle distance at most one the derivative difference cancels
the pole and there are $O(L^4)$ contributing pairs. At larger
distances the sum of the absolute cotangent drift terms per active
particle is $O(L^2+\log N)$, since the shell $2^k<r\le2^{k+1}$
contributes $O(1+L^2 2^{-k})$ by the \emph{cumulative} arc count.
There are $O(L^2)$ active particles. Thus the total drift is
$O(L^4)$. A uniform count per unit arc alone would lose a logarithm.

Set $\ell=L^{-20}$ and $v=t-\ell$. The exponential martingale
bound stopped at the first crossing in either direction gives
\[
 \Prob\left(\sup_{v\le u\le t}|M_u-M_v|\ge\tfrac18,\ 
       \langle M\rangle_t-\langle M\rangle_v\le CL^2\ell\right)
 \le 2\exp\big(-c/(L^2\ell)\big).
\]
The bracket restriction holds on the displacement event. Adding
its exceptional probability and using the drift bound $O(L^4\ell)$
shows that the oscillation of $S$ is below $1/2$ with probability
$1-o(1)$. On the triple event this keeps both
unit-height bands empty throughout. By continuity and the terminal
ordering the tag stays alone inside $(-1/5,1/5)$, with distance
at least $1/3-1/5$ to the other particles. Its absolute drift there
is at most $CL^3$ by the same arc bound. Consequently the triple,
apart from the stated exceptions, implies
\[
 |X_0(t-\ell)+B_0(t)-B_0(t-\ell)|
       \le\gamma_N+CL^3\ell=o(\sqrt\ell).
\]
The probability of the displayed event itself is $o(1)$, by the
independent Gaussian increment and the past-measurable center.
We impose no emptiness or terminal condition when bounding that
probability. Cyclic symmetry, reflection and a union bound over
the six signed deviations now give
\begin{equation}\label{single}
 \Prob(U_0(t)>\gamma_N)\ge(1-o(1))/6 .
\end{equation}

The uncentered increasing events at finite lists of dates are
positively associated. For each ordered pair clip its decreasing
cotangent as a function of the lifted difference inside the
appropriate interval $(0,N)$ or $(-N,0)$, extending constantly at
each end. The clipped system is Lipschitz and cooperative.
For polygonal Brownian drivers, increasing one increment adds a
nonnegative velocity on one interval. Comparison makes the
coordinates increasing functions of independent increments.
Iterating the one-variable covariance inequality gives association
for bounded increasing continuous tests. Pass to Brownian paths by
continuous dependence for fixed clipping, then remove the clipping
by almost sure noncollision on the closed horizon. Increasing
continuous approximations to the indicators of strict inequalities
give the required assertion. We use this only for the original
uncentered process.

\subsection{Localization up to the large cutoff}\label{sub:local}
Put $W=L^{2000}$, rounding lengths to integers when necessary,
and work up to $S_0$. Every fixed power of $L$ is $o(N)$.
On the large ball of Section~\ref{sub:rigid}, let $D_g=L^5$.
A derivative row from any label has mass at most $L^{-400}$
outside distance $W$ through all available lags up to $S_0$.
In fact apply \eqref{weak} at $R=W$ with the global parameters,
using a smooth cutoff with values in $[0,1]$ equal to one near zero and
supported in $[-1,1]$. The error in \eqref{weakerror} is
$o(L^{-400})$ since the first factor $D_g W^{-1/4}=L^{-495}$
is multiplied by $O(L^{5/2}+\log W)$ and the second term is
smaller. The crystal contribution is $O(S_0/W)$ by second
differences and the tail sum. This argument uses no motion past
the actual time interval.

If a path has the smaller bound $1\le D_0\le D_g$ within $2W$ of a
receiver throughout, the decay estimate for its point-source
derivative row holds with $N^{-1}$ replaced by $S_0^{-1}$ and
with that local $D_0$. Indeed when $y\ge C/S_0$ at least half
its squared mass lies within $W$, since the exterior squared
mass is at most $L^{-800}=o(1/S_0)$. Use only
these labels as first index in the directed difference sum before
\eqref{decay}, taking $l=\max(\lceil 8/y\rceil,\lceil D_0\rceil)
\ll W$. The first square terms contribute at least $ly$, and the
cross terms subtract at most two. The same differential inequality
holds until the new floor. In particular the integrated squared norm
through $S_0$ is at most $C(1+\log L+D_0)$.

Use the local scale $b=L^{1/100}$ and repeat the next argument for
the two radii $r=B_0\sqrt{\log L}$ and $r=b^2$, with $B_0$ a
sufficiently large fixed constant.
On the mesh $L^{-30}$ through $S_0$ and labels within $LW$ of
zero, both sign witnesses can be found within this radius with
probability tending to one. The count is polynomial in $L$.
For uniformity one may take witnesses in the half-radius ball.
Start with $D_0=D_g$ on that window and shrink it by $2W$ per
side per step. If $D_j$ bounds displacement over the radius-$r$
ball on the current window, the next bound can be taken as
\begin{equation}\label{shrink}
 D_{j+1}=2+Cr\sqrt{1+\log L+D_j}.
\end{equation}
Indeed for a receiver in the smaller window the whole $2W$
neighborhood stays in the preceding window. On a segment inside
the ball all the collision-free paths have that local bound and
the global displacement and motion bounds. Thus the integrated
local row estimate applies at almost every segment parameter.
Use \eqref{segment} between the shift and the opposite sign witness,
then interpolate time by the global motion estimate. Approximate
both endpoints from inside the ball to pass to arbitrary witnesses
as explained after \eqref{segment}. Since $\log L\le r^2$ eventually,
\[
 \log(1+D_{j+1}/r^2)\le C'+\tfrac12\log(1+D_j/r^2).
\]
The initial logarithm is $O(\log L)$. Thus $O(1+\log\log L)$ steps
suffice for $O(r^2)$, with room to retain $[-10W,10W]$.
We obtain $O(\log L)$ for the free path and may use $D_0=b^5$
throughout the larger ball on this smaller window.

The required local motion over $2\Delta$, $\Delta=b^{-30}$,
also holds. On $[-10W,10W]$ the Brownian oscillations on overlapping
intervals of length $4\Delta$ are at most $b^{-10}$ with probability
tending to one, since the error per test is at most $Ce^{-cb^{10}}$.
Shifts add $O(b^2\sqrt\Delta)$. To check comparison despite the
remote particles, fix $|i_0|\le2W$ and use barriers on
$|j-i_0|\le W$. Mix with the integers in proportion
$\lambda_0=1/(1000D_0)$ as before, add the driver increments and
use translations
\[
 \pm\left(2/1000+10D_0\,|j-i_0|/W+C D_0\log(2D_0)\,u\right).
\]
On the outer half the spatial term alone is at least $5D_0$,
whereas the actual and the mixed starting positions are each
within $D_0$ of their labels and the driver increments are $o(1)$.
At first contact in the inner half compare the neighbors through
distance $10D_0$ by monotonicity in the neighbor position. Barrier
gaps are at least $\lambda_0/2$ since $10D_0/W=o(\lambda_0)$.
Thus the short drift in the required direction is bounded by
$C'D_0\log(2D_0)$. At larger distances use actual positions,
subtracting the crystal contribution, which sums to zero on
complete shells. The absolute error is bounded by
\[
 C\sum_{10D_0<d\le W/3}D_0/d^2+C\sum_{d>W/3}D_g/d^2=O(1)
\]
by the derivative of the cotangent. This rules out contact for
large $C$. At $i_0$ the spatial correction vanishes. The speed term over
$2\Delta$ is $O(b^{-25}\log b)$, giving motion at most $1/20$.

\subsection{The intermediate dates}
We can now apply \eqref{weak} locally at receiver zero with the
new $b$ for $b^{200}\le R\le S_0$. For clarity, in \eqref{rootsum}
use the local decay with $S_0^{-1}$, which contributes $O(1)$
to the dyadic sum. All tests have support within $O_f(S_0)\ll W$.
At each mesh point cut the projections at marked gaps close to
$\pm W$ and extend by zero. Only blocks near the support need
the variance bound and all contributing short pairs are local.
For long distances through $W/3$ the replacement estimates still
use only local displacement whenever an endpoint is in the
support. Beyond that range the absolute rate tails are $O(1/W)$
by $D_g\ll W$ and the same bound for the crystal. The additional
error is $O_f(S_0/W)$. Thus \eqref{weak} has error $o(1)$ here.

For each receiver age $t_0\le t\le S_0$, take $R=t\ge b^{200}$.
A cutoff equal to one near zero and supported in $[-C_0,C_0]$
after scaling gives at least half the backward mass in
$|j|\le C_0 t$ throughout the lags up to $t$. Indeed the
integrated crystal term is $O(1/C_0)$ by dilating a fixed cutoff,
and we choose $C_0$ large before taking $L$ large.
For each dyadic $n$ whose $[n,2n]$ meets this range, put velocity
$B\log L/n$ on
\[
 [n/4,n/2]\times\{|j|\le2C_0 n\}.
\]
Each rectangle has time length $n/4$ and $O(n)$ labels.
There are $O(\log L)$ rectangles with disjoint time interiors,
so the squared norm is $O(B^2(\log L)^3)=o(b^4)$. For $n\le t\le2n$
the radius $2C_0n$ contains the required $C_0t$. Thus at each
derivative in \eqref{segment} at least half the mass is captured
throughout the source interval. The rise is at least $B\log L/8$.
For large fixed $B$ this beats
the free $O(\log L)$ bound with room for one. By \eqref{CM} the
intermediate event above one costs $O((\log L)^3)$.

Now apply association under the original law to the single-date
events through $t_0$, the intermediate event and the event above
one from $S_0$ onwards. Their probabilities have been bounded
separately. By \eqref{single}, \eqref{CM} and \eqref{suff}, the
negative log probability of their intersection is at most
\[
 O(t_0)+O((\log L)^3)+(\Phi(0)+O(\epsilon)+o(1))L^3 .
\]
There is no association assumption about any translated law.
This proves the matching bound for $U_0$ above $\gamma_N$ by letting
$\epsilon\downarrow0$. The mean displacement $\bar U$ is Brownian
with variance rate $1/N$. For any fixed $d>0$,
\begin{equation}\label{center}
 \Prob\left(\sup_{0\le t\le T+d+1}|\bar U(t)|>\gamma_N\right)
 \le 4\exp\left(-\frac{N\gamma_N^2}{2(T+d+1)}\right),
 \qquad N\gamma_N^2/T=N^{(1-a)/2}.
\end{equation}
This error is negligible even compared with $\exp(-CL^4)$ for any
fixed $C$. Subtract it for sufficiency and use the necessary bound
with unit loss for the reverse inequality. It also transfers the
free maxima. This completes \eqref{common} for both conventions.

\section{The particle at its first reading}\label{sec:tagwait}
The initial cost for the tag is determined by displacements of
order $L$ on order $L$ labels. We prove that this configuration can
recover by the first comparison at lower cost, and that it cannot
supply a leading bias late in the record.

\subsection{Tracking and the one-reading cost}
Let $x(t)$ be an ordered piecewise linear path from the integers,
with all circular gaps positive. Add the deterministic velocity
$h_0=\dot x$ to the Brownian drivers. For $D'=X^{h_0}-x$ we have
\[
 dD'=dB+\cL_c D'\,dt+b(x)\,dt
\]
with configuration-averaged rates. If
$F(s)=\int_0^s\norm{b(x(u))}_\infty\,du$, then
\begin{equation}\label{track}
 \Prob\{\norm{D'(s)}_\infty>F(s)+u\}\le 2N e^{-u^2/(2s)},\qquad u>0 .
\end{equation}
Indeed for each sign apply It\^o's formula to
$e^{-\lambda F(s)-\lambda^2 s/2}\sum_i e^{\pm\lambda D'_i(s)}$.
For $\psi(x)=e^{\pm\lambda x}$ the edge terms sum to
\[
 -\sum_{i<j}c_{ij}(D'_i-D'_j)(\psi'(D'_i)-\psi'(D'_j))\le0
\]
before multiplication by the common positive factor.
The remaining drift is nonpositive
by construction. Localize inside the chamber and use Fatou's lemma
to bound the expectation by $N$, then optimize $\lambda>0$.
The deterministic shift preserves almost sure noncollision by
Cameron--Martin. In particular, for an unforced path at a given
$s>0$, $M_s=\norm{U(s)}_\infty\le C\sqrt{sL}$ with probability
tending to one, using the constant path $x_i=i$.

If $U_0^h(w)\le-r$, order forces $U_{-k}^h(w)\le-r+k$ for
$0\le k<N$. From \eqref{contract}, whenever $(r-M_w)_+\le N$,
\begin{equation}\label{crowd}
 \frac12\norm h_{[0,w]}^2\ge
 \frac1{2w}\sum_{k=0}^{N-1}(r-M_w-k)_+^2
 \ge\frac{(r-M_w)_+^3}{6w}.
\end{equation}
The last step integrates a decreasing function. The restriction on
$r$ is automatic at any of the polynomial-in-$L$ budgets below by
\eqref{contract} at label zero.

Fix $0<\tau<1/2$ and use the displacements
\[
 p_{-k}(r)=-[r-(1-\tau)k]_+,\qquad 0\le k<N.
\]
Put $H=L^{3/5}$ and $r_*=zL+H$. Interpolate displacements linearly
from zero to $p(r_*)$ at $w$, then to $p(zL)$ at $s=w+1$.
All gaps are at least $\tau$ and the gap after label zero opens.
The absolute deterministic drift along the path is
$O_\tau(\log(2+r_*))$. Through distance $4(1+r_*)$ each physical
distance on the circle is at least $\tau$ times cyclic label
distance, giving a harmonic sum. At larger distances subtract the
crystal drift, with error $O(r_*/d(i,j)^2)$ per term by
differentiation. The crystal terms cancel on complete shells.
By \eqref{track}, for $w=d$ or $d/L$ with fixed $d>0$, the resulting
velocity $h_0$ gives with probability tending to one
\begin{equation}\label{return}
 U^{h_0}_0(w)=-zL-H+o(H),\qquad
 \min_i U^{h_0}_i(w+1)\ge-zL-o(H).
\end{equation}
Here $\sqrt L+\log(2+r_*)=o(H)$. The action of the two legs is
\begin{equation}\label{ramppay}
 \frac12\norm{h_0}^2=
 \frac{r_*^3}{6(1-\tau)w}
  +O_\tau\left(\frac{r_*^2}{w}+(1+r_*)H^2\right).
\end{equation}
The first leg uses the integral sum for the squares of the ramp.
On the second, $O_\tau(1+r_*)$ labels move at most $H$ each.
For persistence we take $z=0$ when $w=d/L$, so the first leg then
costs $O_d(L^{14/5})=o(L^3)$. For $w=d$ and fixed $z$ the second
leg costs $O_\tau(L^{11/5})=o(L^3)$. In choosing $H$ we need
$H/\sqrt L\to\infty$ for tracking and $L H^3=o(L^3)$ at the
shorter wait. Both hold for the chosen exponent.

For the reading alone, at either wait and fixed $z>0$ we obtain
\begin{equation}\label{tagmarginal}
 -\log\Prob(Y(w)\le-zL)\sim z^3 L^3/(6w).
\end{equation}
For necessity enlarge $M_w\le C\sqrt{wL}$ by any fixed fraction
less than one of $(zL-C\sqrt{wL})^{3/2}/\sqrt{3w}$ and use
\eqref{crowd}. For sufficiency keep just the first leg, including
$H$, in \eqref{ramppay}, then use \eqref{CM} and send $\tau$ to
zero. A unit change of threshold leaves these bounds unchanged and
\eqref{center} transfers them to the centered tag. At $d/L$ this
one-reading cost has order $L^4$. A fixed positive depth in units
of $L$ is therefore unavailable at the $L^3$ cost of persistence.

\subsection{Loss of the initial displacement}
Cut the drivers at either $s=w$ or $s=w+1$. From the subsequent
increments start a comparison crystal, with displacements $V^f(t)$
at age $t$ and post-cut component $f$ of the same shift $h$.
For any fixed $C_*$, on a typical base set uniformly for
$\norm h\le C_* L^{3/2}$,
\begin{equation}\label{tagmemory}
 |U^h_0(s+t)-V^f_0(t)|\le C\sqrt L,\qquad S_0\le t\le T .
\end{equation}
Indeed write $U^h(s)=U(s)+D'$ with
$\norm{U(s)}_\infty\le C\sqrt L$ by \eqref{track} and
$\norm{D'}_2\le\sqrt s\,\norm h_{[0,s]}=O(L^{3/2})$ by
\eqref{contract}. The difference from the restarted crystal
propagates this vector by one stochastic matrix. The comparison
path is within $O(L^4)$ of the lattice by \eqref{rigid}, so by
supremum contraction both paths have this bound. Their secants
satisfy the floor \eqref{floor}. By \eqref{decay} the part due
to $D'$ is bounded by
\[
 C L^{3/2}\big(N^{-1/2}+t^{-1/2}+e^{-ct/L^4}\big)=o(1)
\]
at these ages. The $U(s)$ part stays $O(\sqrt L)$.
These estimates use the density convention after \eqref{ptrow}
and require no sharp kernel limit from a displaced configuration.

At the earlier ages Section~\ref{sub:local} applies directly to the
free crystal on the increments after the deterministic cut. Its
smaller local ball contains the zero shift and its retained label
window contains zero. Hence
\begin{equation}\label{earlyfree}
 \max_{0\le k\le S_0,\ k\in\Z}|V^0_0(k)|
      =\Op(\log L)=\op(H).
\end{equation}

\subsection{Combining the two parts of the input}
For the necessary bound work at $s=w$ and allow a unit loss in
the uncentered inequalities. On the common typical set let a shift
of norm at most $C_* L^{3/2}$ succeed and put
$z=(-U_0^h(w))_+/L$. By \eqref{crowd} and the free bound on $M_w$,
$z$ is bounded at $w=d$ and is $O(L^{-1/3})$ at $w=d/L$.
By \eqref{tagmemory} the same post-cut shift must give
$V^f_0(j)\ge-zL-o(L)$ for all late tests. Thus by \eqref{need}
and disjointness of the input intervals, at $w=d$,
\begin{equation}\label{jointtag}
 \frac{\norm h^2}{2L^3}\ge
 \frac{z^3}{6d}+\Phi(z)-O(\theta^3)-o(1).
\end{equation}
At $w=d/L$ the post-cut part alone gives
$\Phi(0)-O(\theta^3)-o(1)$. For any positive $c$ below the
respective limiting minimum choose $C_*>\sqrt{2c}$ and $\theta$
sufficiently small. Enlargement by $\sqrt{2cL^3}$ excludes success.
This gives the desired lower bounds on cost.

For sufficiency cut at $s=w+1$, using \eqref{ramppay} through $s$
and \eqref{lift} with the chosen $z$ afterwards. Extend the noise
by one unit for the fresh comparison if needed. Now the test ages
are $k=j-1$, including zero. On \eqref{return}, by stochastic
propagation of the initial difference and positivity of $f$,
\[
 U^h_0(s+k)\ge-zL-o(H)+V^f_0(k)
             \ge-zL-o(H)+V^0_0(k).
\]
Through $S_0$ this exceeds the true reading at $w$ by at least
$H/2$ with high probability by \eqref{earlyfree}. At later ages
\eqref{tagmemory} and Lemma~\ref{lem:late} instead give the lower
bound $-zL+\epsilon L-O(\sqrt L)$. The squared input norms add.
Use \eqref{CM} and then let $\epsilon,\tau\downarrow0$.
Take $z=0$ at the shorter wait and minimize at the fixed wait.
The derivative of the objective on $(0,m)$ is
$z^2/(2d)-(m-z)^2/(2mA)$, giving \eqref{tagopt}.
To transfer both bounds, on the complement of the exception in
\eqref{center} each comparison changes by at most $2\gamma_N<1$.
Thus centered success implies the uncentered inequalities with
unit loss, and the constructed uncentered surplus exceeds one.
The exceptional probability is negligible relative to the
probabilities on both sides.

\begin{corollary}[Displacement of the group]\label{cor:ramp}
At $w=d$ under either conditioning $E_w$, $-Y(w)/L$ converges in
probability to $z_*$ of \eqref{tagopt}. For every fixed $C>0$,
in the same conditional probability,
\[
 \frac1{L^3}\sum_{|i|\le CL}
 \left|U_i(w)+\ind_{i\le0}\,(z_*L+i)_+\right|^2\longrightarrow0 .
\]
\end{corollary}
\begin{proof}
Write $I$ for the minimum in \eqref{jointtag} without its errors.
For each fixed $\eta>0$, the enlargement of the typical set above
by $\sqrt{2(I+\eta)L^3}$ covers a fraction tending to one of the
successful paths by the proved cost and Gaussian isoperimetry.
For centered success also discard \eqref{center}.
As $\eta,\theta\downarrow0$ after the large-$N$ limit, strict
minimality forces $z\to z_*$ on these representations. In particular
$z>0$ for small tolerances. For $D'=U^h(w)-U(w)$,
\eqref{contract} and \eqref{need} give
\[
 \norm{D'}_2^2/L^3\le
 2d\{I+\eta-\Phi(z)+O(\theta^3)+o(1)\}.
\]
On the support of $p_{-k}=-(zL-M_w-k)_+$, $0\le k<N$,
we have $D'_{-k}\le p_{-k}$. Hence
$\norm{D'-p}_2^2\le\norm{D'}_2^2-\norm p_2^2$.
The normalized upper bound and $\norm p_2^2/L^3$ both tend to
$z_*^3/3$ as the tolerances vanish. On the stated label window the
free vector of supremum $O(\sqrt L)$ is negligible at this squared
scale, as is the adjustment from $p$ to the displayed ramp. This
proves the assertion for the successful endpoint. No individual
gap size is determined by the conclusion.
\end{proof}

\section{Short surface waits and a necessary depth}\label{sec:short}
Return to \eqref{surface}. Write $X_t=X_t(0)$ when no spatial
argument occurs. We first quantify two effects of the prelude.

\paragraph{Memory.}
Start a fresh flat solution $Z$ at the cut $w$, driven by the subsequent
increments. For $w\le L^p$ with fixed $p>0$, a free prelude satisfies
with probability tending to one
\begin{equation}\label{prebound}
 |X_w(x)|\le C\sqrt{\log(1+w)}
        \big(\sqrt L+\sqrt{\log(2+|x|)}\big)\qquad(x\in\Z^2)
\end{equation}
by the height tail and a summable union bound. The bound includes
zero wait. With arbitrary common subsequent input $f$, the
difference of the continuation from this state and the fresh
film $Z^f$ is a probability average of $X_w(x)$.
Its absolute value at zero through $T$ is $O(\sqrt{L\log(1+w)})$
by \eqref{heat}, or Jensen and Poisson jump domination. A change
$h_0$ supported before $w$ contributes at most
\begin{equation}\label{smemory}
 C\norm{h_0}\sqrt{w/(1+j)}
\end{equation}
to the height at $w+j$, uniformly in that common future input,
by integrating the squared row bound in \eqref{surfrow}.
For $j\ge S_p=L^{p+300}$ these errors together are $o(L)$ for
$\norm{h_0}=O(L^{3/2})$. In particular all the necessary tests
in $[\theta L,L]$ in log age are available. Indeed $S_p<e^{\theta L}$ for large $L$ at every fixed
$\theta>0$. Thus \eqref{need} applies after discarding the entire
initial interval through $S_p$.

Consequently, for every fixed $0<\epsilon<m$ and $w\le L^p$,
\begin{equation}\label{forced}
 \Prob(E_w,\ X_w>-(m-\epsilon)L)\le e^{-c_\epsilon L^3}.
\end{equation}
Indeed from the typical set of \eqref{prebound} and the fresh late
estimates, a shift of norm at most $C_*L^{3/2}$ reaching this event
would force $Z^f(j)\ge-(m-\epsilon)L-o(L)$ at those late tests.
Equation \eqref{need} requires a positive cubic action. Choose
$\theta$ small and enlarge by a strictly smaller radius in action
units. This proves \eqref{forced}. No condition on the state away
from the measured site under success has been assumed.

\paragraph{A pulse and its recovery.}
An input of integrated physical force $-r$ at zero, constant
during a last interval of length $\tau\le w$, costs $r^2/(4\tau)$.
It lowers the reading at $w$ by at least $re^{-4\Lambda\tau}$
by the no-jump term in \eqref{surfrow}. At every $w+j$, $j\ge1$,
the reduction is at most $(1-c_{\mathrm{p}})r$ and at most $Cr/(1+j)$.
In fact each entry of a kernel of duration at least one is at most
$1-c_{\mathrm{p}}$ for a fixed $c_{\mathrm{p}}>0$. Over its last unit, from a site different
from the target keep no jumps, and from the target keep exactly one
prescribed jump, of probability at least $\lambda e^{-4\Lambda}$.
The decay follows from \eqref{heat}. Thus for sufficiently small
fixed $\tau_0>0$ a pulse of duration $\tau\le\tau_0$ gains at least
$c_{\mathrm{p}}r/2$ in every comparison. These statements apply on top of
any other input, by using the new pair of paths.

For later use, if $w>0$ tends to zero and $a_0>0$ is fixed, then
\begin{equation}\label{shorttail}
 \cB_w(a_0 L)\sim a_0^2 L^2/(4w).
\end{equation}
The row norm is at most $\sqrt{2w}$ by mass, so oddness and
enlargement give the lower bound on cost. Use the pulse with
$\tau=w$ and $r=(a_0+\epsilon)L$ and then \eqref{CM} for the
upper bound. Send $\epsilon\downarrow0$.

\subsection{The competition for a vanishing wait}
Suppose $wL\to d\in[0,\infty)$. On the typical sets just used,
$X_w=o(L)$. For a successful shift $h$ of norm at most
$C_*L^{3/2}$ let $z=(-X^h_w)_+/L$. The prelude norm bound gives
\begin{equation}\label{presmall}
 zL\le |X_w|+\sqrt{2w}\,\norm h_{[0,w]} .
\end{equation}
Thus $z$ is bounded and tends to zero for $d=0$. For $d>0$ the
prelude action divided by $L^3$ is at least $z^2/(4d)-o(1)$.
The fresh comparison with the remaining part of $h$ and
\eqref{need} give at least $\Phi(z)-O(\theta^3)-o(1)$ in the same
units. For $d>0$, adding these bounds uses each part of the shift once.
For $d=0$, the late bound alone approaches $\Phi(0)$ as $\theta$
decreases. As in the proof of \eqref{jointtag}, enlarge with any
fixed action in cubic units below the proposed limit, choosing
$\theta$ small enough to exclude success.

For $d>0$ fix $z>0$ and apply the pulse on $[0,w]$ with $r=zL$.
It costs $z^2L^2/(4w)=(z^2/(4d)+o(1))L^3$.
The reading becomes $-zL+o(L)$ on the typical set. By the pulse
recovery, through $S_0$ each comparison gains at least $c_{\mathrm{p}}zL/2$,
which dominates the free $\Op(\log L)$ maximum absolute increment
there by \eqref{osc}. At $j\ge S_0$, \eqref{prebound} and
\eqref{smemory} with $w$ bounded give $o(L)$ memory. Apply the
nonnegative input \eqref{lift} to the fresh comparison after $w$
with this $z$. It preserves the early inequalities by order and
provides strict slack at every later test. Thus \eqref{CM} gives
the sum of the two actions to leading order as $\epsilon\downarrow0$.
For $d=0$ omit the pulse, use $z=0$ and supplement the late input
by the dyadic inputs of Proposition~\ref{prop:ray} starting at $w$.
They gain $cB\log L$ through $S_0$ even for the actual initial
state, so the increment bound suffices. They have squared norm
$O((\log L)^3)$ and hence cross term $o(L^3)$ with the late input.
This includes $w=0$.

For $d>0$ the objective has derivative
$z/(2d)-(m-z)^2/(2mA)$ on $[0,m]$ and increases beyond $m$.
This proves the asserted unique optimizer. Outside any fixed
neighborhood of it the minimum is strictly larger. Applying
\eqref{presmall} and the late lower bound to the restricted event
and enlarging with an intermediate action shows its probability
is exponentially smaller than $\Prob(E_w)$. Positive readings
correspond to $z=0$, which is excluded in the same way.
This proves the surface concentration statement.

If $w\to0$ and $wL\to\infty$, combine \eqref{forced} with
\eqref{shorttail} at $a_0=m-\epsilon$. The latter cost is
$o(L^3)$, giving the lower bound in \eqref{intermediate} as
$\epsilon\downarrow0$. For sufficiency a single pulse of height
$(m+\epsilon)L$ on $[0,w]$ gives the early margin just proved and
loses only $o(L)$ of its gain at ages above $S_0$. The free
maximum depth in the fresh comparison is at most $mL+o(L)$ with
probability tending to one. Equation \eqref{CM} proves
\eqref{intermediate}.

\section{A surface with a long prelude}\label{sec:old}
We now prove \eqref{old}. Let $U=w\wedge T$ and
$\ell=\log U$ with $\ell/\log L\to\infty$. We keep the actual
initial age in all the dynamics. Use $B_*=L^8$ and the first
radius in \eqref{choices}. Write $R_t$ for \eqref{surfrow}
at $(t,0)$ for the same pair of solutions. Let $Q_w^{[b,b']}$ be
the constant-rate row at $(w,0)$ restricted to lags in $[b,b']$.
For any cutoff $1\le b\le U$ we have
\begin{equation}
 \ip{R_w-R_{w+j}}{Q_w^{[b,U]}}
 =\int_b^{b\vee(j\wedge U)}2\sum_y p^c_{w,0}(u,y)p^D_u(y)\,du+O(1),
                     \qquad 1\le j\le T .                 \label{loss}
\end{equation}
This identity holds for all ages with $U\ge1$. At lags above $j$ use
\eqref{oldcancel} to integrate
$Cu^{-1}(j/u)^{\alpha/2}$ against bounded mass. Below $j$ the
later row costs at most $C/j$ per unit lag. In particular
\eqref{loss} is bounded below by $-C$ deterministically.
For $b=B_*$ the right side is
\begin{equation}\label{sharpLoss}
 (g+o(1))\big(\log(j\wedge U)-\log B_*\big)_++O(1)
\end{equation}
simultaneously over the shift ball on the good set of
Proposition~\ref{prop:surface}. Use \eqref{unif} against
$\norm{p^D_u}_2=O(u^{-1/2})$ and
$2p^D_{2u}(0)=g/u+O(u^{-2})$. The factor $g$ comes from one reference row. The full
variance of an increment would include a second contribution
from noise after $w$.

\subsection{Free increments with a common reference}
Put $k_0=(\log L)^2$. With probability tending to one,
\begin{equation}\label{freeold}
 X_w-X_{w+j}\le (m+o(1))\log j,\qquad e^{k_0}\le j\le T
\end{equation}
at integer offsets. Furthermore, in each of $\lceil L^3\rceil$
equal subintervals of $[T/2,T]$ some such deficit is at least
$(m-o(1))L$. Through $e^{k_0+1}$ all absolute increments are
$O(k_0)$ with high probability by \eqref{osc} and a union bound.

Here are the details of the first two assertions. On a band
$e^k\le j\le e^{k+1}$ compare each free increment with the
increment of $G$ on the same noise. On the good set the squared
norm for the response of the residual is $O(1+\log B_*)+o(k)=o(k)$,
uniformly for $k\ge k_0-1$. Indeed for prelude lags above $j$
use the cancellation in \eqref{oldcancel} separately for each
solution, and on the rest use \eqref{unif} up to lag $2j$, with
\eqref{heat} for small lags. Only the poles $w,w+j$ and lags
through $2T$ are needed. Intersect each weak sign of this symmetric
residual with the good set, retaining probability at least $0.49$.
Enlarge by $B\sqrt k$. Thus the residual is $o(k)$ except with
probability at most $2e^{-cB^2 k}$ per test. Choose $B$ large
before taking the union.

In the Gaussian increment omit the common noise before
$(w-e^{k+1})_+$. The omitted difference has bounded variance by
\eqref{oldcancel}, so even its maximum absolute value over the
band is $\op(k)$ with exponentially small failure for each fixed
fractional tolerance. The retained reference is one variable of
variance $O(k)$ counted only once per band. With the same precision
it can also be removed. The remaining future values have ages
between $e^k$ and $2e^{k+1}$ from the cut, hence satisfy
\eqref{dist} by \eqref{covs}--\eqref{fourier}. The upper estimate
of Section~\ref{sub:tree} and summation of the band errors give
\eqref{freeold}. Use the same argument with cutoff $T$ and
$k=L+O(1)$ for the last half of the record and the lower estimate
on each prescribed subinterval. The number of such intervals is
polynomial in $L$.

\subsection{One reference row controls the cost}
For necessity take one free low date $j_i$ in each last-half
subinterval, with $n=\lceil L^3\rceil$. From this typical set
a successful shift $h$ must satisfy
\[
 (m-o(1))L\le
 \ip{n^{-1}\sum_i R_{w+j_i}-R_w}{h}.
\]
On the window of noise after $w-U$ the averaged future row has
bounded squared norm. Indeed the pairings are at most
$C\log(1+2T/(1+|j_i-j_l|))$ by \eqref{heat}.
The same and adjacent subintervals cost $O(L/n)$ in the normalized
double sum. The rest cost $O(1)$ since
$n^{-1}\sum_{k=1}^n\log(1+2n/k)=O(1)$, with constants immaterial.
The difference from earlier noise, present only when $w>T$,
has bounded norm by \eqref{oldcancel} and the triangle inequality.
Finally on the window the initial row differs in norm from
$Q_w^{[0,U]}$ by $O(\sqrt{\log B_*})+o(\sqrt\ell)=o(\sqrt\ell)$
by Proposition~\ref{prop:surface}. The squared norm of this comparison row
is $g\ell+O(1)$. In particular, extending the truncated comparison
row by zero on the older noise,
\[
 \left\|n^{-1}\sum_i R_{w+j_i}-R_w+Q_w^{[0,U]}\right\|
 \le O(1)+o(\sqrt\ell)=o(\sqrt\ell).
\]
Thus within the radius $L^2$ the scalar product bound forces
$\norm h\ge(m-o(1))L/\sqrt{g\ell}$. Enlarge with radius
$(1-\epsilon)mL/\sqrt{g\ell}$, which is $o(L^2)$. Since $m^2=2g$,
letting $\epsilon$ decrease gives the necessary cost
$(1-o(1))L^2/\ell$.

For sufficiency use the prelude shift
\[
 h=-\lambda_* Q_w^{[B_*,U]},\qquad
 \lambda_*=(1+\epsilon)mL/(g\ell).
\]
At $\log j\ge k_0$ the loss from dropping $\log B_*$ in
\eqref{sharpLoss} is a vanishing fraction uniformly since
$\min(k_0,\ell)\gg\log L$. Also
$\log(j\wedge U)/\ell\ge\log j/L$.
Thus the gain beats \eqref{freeold} with fixed relative slack.
Earlier the gain is at least $-C\lambda_*$ by \eqref{loss}.
Add a negative pulse as in Section~\ref{sec:short} of duration
$\tau_0$ and physical height $C'(k_0+\lambda_*)$. It has norm
$o(L/\sqrt\ell)$ because $\ell\le L$ and $\ell\to\infty$.
It improves all comparisons and covers the early deficits for large
$C'$. The main input has action
\[
 \frac{\lambda_*^2}{2}\int_{B_*}^U 2p^D_{2u}(0)\,du
 =\big((1+\epsilon)^2+o(1)\big)\frac{L^2}{\ell}.
\]
The pulse changes this by $o(L^2/\ell)$, including the cross term.
Since $L/\sqrt\ell\to\infty$, the linear cost in \eqref{CM} is
also negligible. Let $\epsilon\downarrow0$.
This proves \eqref{old} uniformly along the allowed sequences,
including $w\ge T$.

The same single-row estimate gives for fixed $a_0>0$ and
$\log t/\log L\to\infty$, $\log t=O(L)$,
\begin{equation}\label{oldtail}
 \cB_t(a_0 L)\sim a_0^2 L^2/(2g\log t).
\end{equation}
Indeed $X_t=\op(L)$ by its subgaussian bound and the full response
has squared norm $(g+o(1))\log t$ on the ball, giving necessity
by enlargement. Pairing with $-Q_t^{[B_*,t]}$ multiplied by
$(a_0+\epsilon)L/(g\log t)$ gives the matching sufficient reduction
on the typical set. This also verifies the example of truncation
following Theorem~\ref{thm:ages}.

\section{Preparing a surface at intermediate ages}\label{sec:split}

Assume $w_0\le w\le L^p$ for fixed $w_0,p>0$. At these ages
a large displacement can change the slopes enough that using
the stationary diffusivity for the entire prelude can give a
wrong answer. We separate the recent input, treated by the full
nonlinear equation, from the earlier input, treated by the long-lag
row estimate. The interval left between them has negligible
effect on the reading at the required accuracy.

Put
$n=\log L$, $Q=\log(1+w)$, $R_0=L/\sqrt Q$, and fix
$\nu>10+10/\alpha$ with $\alpha$ from Section~\ref{sec:surface}.
Define
\begin{equation}\label{cutoffs}
 H=\min(w,L^2 n^{-\nu}),\qquad K_*=L^2 n^\nu,\qquad
 V_*=\int_{K_*}^{K_*\vee w}2p^D_{2u}(0)\,du ,
\end{equation}
where $V_*=0$ when $w\le K_*$. Set
\begin{equation}\label{split}
 J_w(y)=\min_{0\le r\le y}
        \left\{I_H(r)+\frac{(y-r)^2}{2V_*}\right\}.
\end{equation}
For $V_*=0$ the second term is zero at $r=y$ and $+\infty$
otherwise. Dependence on $L$ in $J_w$ is understood.

\begin{proposition}\label{prop:split}
In this range,
\[
 \cB_w(a_0L)\sim J_w(a_0L)\quad(a_0>0\ \text{fixed}),\qquad
 C_T(w)\sim J_w(mL).
\]
In particular at $w=d>0$ fixed we have
$C_T(d)=I_d(mL)+o(L^2)$ and $I_d(mL)\asymp L^2$.
\end{proposition}

\subsection{An endpoint estimate}
Let $u^f$ solve the deterministic equation with velocity input
$\sqrt2\, f$. The same secant bounds hold without noise. In particular,
for $t\ge w_0$ and $r,h\ge0$,
\begin{align}
 I_t(r)&\asymp r^2/\log(1+t),\label{Ibound}\\
 0\le\sqrt{I_t(r+h)}-\sqrt{I_t(r)}
       &\le Ch/\sqrt{\log(1+t)} .\label{Iincr}
\end{align}
The lower bound uses the row norm. For the other direction add
a negative input of magnitude $b_0/(1+u)$ at lag $u\in[0,t]$
on the ball of radius $C\sqrt{1+u}$ about zero. By \eqref{heat}
the ball contains at least half the mass for sufficiently large
$C$. The gain in depth is at least $c b_0\log(1+t)$ and the squared
norm is $O(b_0^2\log(1+t))$. Superpose on a near minimizer and use
the triangle inequality. This proves both bounds.

Here $\log(1+H)\asymp Q$ and $V_*\le C Q$ by \eqref{heat}.
Thus $J_w(y)\asymp y^2/Q$ by minimizing the corresponding quadratic
bounds, and $J_w$ is continuous and nondecreasing. Monotonicity
also follows by reducing the two nonnegative depths in a split.
For $y=O(L)$,
\begin{equation}\label{Jincr}
 J_w(y+\epsilon L)-J_w(y)\le C\epsilon R_0^2,\qquad 0<\epsilon\le1 ,
\end{equation}
by adding the increment to the inner depth in \eqref{Iincr}.
At a minimizing $r$, if $V_*>0$, then
\begin{equation}\label{multiplier}
 \lambda_*=(y-r)/V_*\le CL/Q .
\end{equation}
When $r<y$, compare to the split with $r+h$ for arbitrarily small
$h>0$. The increase of $I_H$ is at most $C(rh+h^2)/Q$ by
\eqref{Ibound}--\eqref{Iincr}. Divide by $h$ and let $h\downarrow0$.
The case $r=y$ is immediate. This bound remains useful for very
small positive $V_*$.

\subsection{Uniform decomposition of the controlled height}
Use any prelude shift of norm at most $C_* R_0$. Split according to
lag from $w$. The inner input $f$ occupies $[0,H]$, the outer
input $h$ occupies $[K_*,w]$ when present, and the middle part
occupies the intervening lags. Deleting the middle part changes
the reading by $o(L)$. Indeed if present then $Q\gtrsim n$ and
its squared row norm is bounded by
$C\int_H^{K_*}(1+u)^{-1}\,du=O(\log n)$ by \eqref{heat}.
Thus the deletion error is $O(L\sqrt{(\log n)/n})$. We drop the
action on this interval in the necessary bound and use zero input
there in the construction.

On a common set of probability tending to one, uniformly for the
indicated inputs, we claim
\begin{align}
 X_w^h-X_w&=\ip{Q_w^{[K_*,w]}}{h}+o(L),\label{outer}\\
 X^{h+f}_w(x)-X^h_w(x)&=u^f_H(x)+o(R_0),
                      \qquad |x|\le L^{p+5} .\label{inner}
\end{align}
Use a zero row if the outer interval is empty and translate the
inner input in time for $u^f$. For \eqref{outer} use the second
choice in \eqref{choices} with sufficiently large fixed $C_1$.
The squared row error over the outer interval is $o(Q)$, so
Cauchy--Schwarz gives the assertion.

First prove \eqref{inner} without $h$. On the inner interval let
$W=X^f-X$ and subtract the equation for $u^f$ from that for $W$.
The difference starts at zero. After adding and subtracting
$F_i(\nabla_e W)$ it has an elliptic secant operator between
$W$ and $u^f$ and an additional divergence of the flux
\[
 F_i(\nabla_e X+\nabla_e W)-F_i(\nabla_e X)-F_i(\nabla_e W).
\]
This flux has absolute value at most $2\Lambda|\nabla_e X|$
uniformly in the controlled slopes. With high probability throughout
the prelude, at every bond based at $y$,
\[
 |\nabla_e X_s|\le C_p\big(n+\sqrt{\log(2+|y|)}\big).
\]
This follows by the unit-interval gradient tails, summing over the
polynomial number of time intervals and over the lattice.
Sum by parts in the kernel representation of the difference.
In a slab $r^2\le u\le4r^2$ the integral of $|\nabla p|$ on shell
$i$ from \eqref{shell} is at most $Cr(1+i)^C e^{-ci}$
by Cauchy--Schwarz and the volume bound. For $|x|\le L^{p+5}$
and $r\le\sqrt H$, the slope bound there is
at most $C_p'(n+\sqrt{\log(2+i)})$. At bounded lags use \eqref{heat} on both
ends of each edge. Summing shells and then dyadic slabs gives
\[
 \sup_{|x|\le L^{p+5}}|W_w(x)-u^f_H(x)|
       \le C_p(1+\sqrt H)n=o(R_0).
\]
The kernel tail also justifies the spatial summation by parts.

To restore $h$, compare the changes caused by $h$ with and without
$f$. At $w-H$ they are identical and have supremum $O(L)$ by
the row bound. Whenever $h$ is present, it ceased at least
$K_*-H$ earlier. On the intervening unforced interval the common
profile evolves calorically with supremum $O(L)$ throughout.
Thus its values at $x,y$ at $w-H$ differ by at most
$CL(|x-y|/\sqrt{K_*})^\alpha$ by interior H\"older regularity,
using the supremum for large distances. During the final $H$ the
two changes propagate that profile by two probability kernels.
Subtract the same profile value at the target and use \eqref{heat}.
The two outputs differ by at most
$CL((1+H)/K_*)^{\alpha/2}=o(R_0)$.
Indeed $Q\le C_p n$ and
$((1+H)/K_*)^{\alpha/2}=O(n^{-\nu\alpha})$ when $h$ is present.
The quantity just estimated is
\[
 (X_w^{h+f}-X_w^f)-(X_w^h-X_w)
   =(X_w^{h+f}-X_w^h)-(X_w^f-X_w)
\]
at every site. Together with the estimate without $h$ this proves
\eqref{inner} without linearizing the large controlled slopes.

\subsection{Necessity and recovery}
\begin{proof}[Proof of Proposition~\ref{prop:split}]
On the typical set also take $|X_w|=o(L)$ by the height bound.
For a shift reaching depth $y=a_0L$, \eqref{outer}--\eqref{inner}
show that the sum of the positive depths from the two inputs is at
least $y-o(L)$. Excess can be dropped by monotonicity. The inner
part costs at least $I_H$ at its depth, the outer part at least
the squared depth divided by $2V_*$ by Cauchy--Schwarz.
The input intervals are disjoint, so the action is at least
$J_w(y)-o(R_0^2)$ by \eqref{Jincr}. Taking $C_*$ sufficiently large
by \eqref{Ibound}, enlarge with action $J_w(y)-\epsilon R_0^2$
for small fixed $\epsilon$, then let $\epsilon$ decrease. This
gives the necessary cost for the tail. For $E_w$ use
\eqref{forced} and this estimate at $(m-\epsilon)L$, then
\eqref{Jincr}, since $R_0^2=o(L^3)$.

For the sufficient bound on $E_w$ use $y=(m+\epsilon)L$, a minimizing
split $r$, and $h=-\lambda_* Q_w^{[K_*,w]}$ if present. Take an inner
input within one unit of the minimal action such that
$u_H^f(0)=-r=\min_x u^f_H(x)$. This is possible for $r>0$ by
replacing a near minimizer by $-|f|$, scaling down and translating.
Comparison gives at least the original depth after replacement.
Continuity in $\ell^2$ of the endpoint under scaling gives a scale
with minimum $-r$, attained because a square-summable vector vanishes
at infinity. Translation preserves the dynamics and cost. For $r=0$
take zero. Equations \eqref{outer}--\eqref{inner} now give a
reading at most $-y+o(L)$. This alone gives the sufficient bound
for the marginal tail by using $(a_0+\epsilon)L$ in place of $y$,
\eqref{CM} and \eqref{Jincr}.

For recovery, the contribution of $h$ alone to any increment
is at least $-C\lambda_*$ by \eqref{loss}. When present this is
$-o(R_0)$ by \eqref{multiplier} since then $Q\to\infty$.
The additional change caused by $f$ propagates after $w$ by a
probability kernel. Through ages $1\le j\le L^{p+4}$ its contribution
to the increment is at least $-o(R_0)$ by \eqref{inner} and the
location of the deterministic minimum. More explicitly, if
$D_f(x)=X^{h+f}_w(x)-X^h_w(x)$ and $P_j$ is the backward kernel
from $(w+j,0)$ to the cut for this pair, the contribution is
\[
 \sum_x P_j(x)\big(D_f(x)-D_f(0)\big).
\]
Inside the test ball the parenthesis is at least
$u^f_H(x)-u^f_H(0)-o(R_0)\ge-o(R_0)$. The mass outside
$|x|\le L^{p+5}$ is exponentially small by \eqref{heat} and the
global height change is $O(L)$ by the row bound at the cut.
Free increments in this range are $O(\log L)$ with high probability
by \eqref{osc}. A pulse of duration $\min(\tau_0,w_0)$ and norm
$o(R_0)$ suffices to give strict clearance throughout. Choose its
height to dominate the deterministic vanishing error bounds times
$R_0$ and the free bound, using the positive fraction in the
pulse estimate of Section~\ref{sec:short}.

Beyond $L^{p+4}$ the total prelude input has remaining effect
$O(R_0\sqrt{w/j})=o(L)$ by \eqref{smemory}. The free future
heights are at least $-mL-o(L)$ with high probability by the
flat estimate through $T+w$ since $\log(T+w)=L+o(1)$.
The reading has the fixed $\epsilon L$ margin. Thus \eqref{CM}
applies, and the cross cost of the pulse is $o(R_0^2)$. Use
\eqref{Jincr} and send $\epsilon\downarrow0$ to finish.
\end{proof}

\subsection{Fixed age and an example without a limit}
Suppose $F_i(r)/r\to c_i$ at infinity. The rescaled forces
$F_i(Lu)/L$ converge uniformly on compact sets to $c_i u$, by
the limit away from zero and the common Lipschitz bound near zero.
At a fixed age $d$ rescale inputs and heights by $L$. All relevant
rescaled inputs have bounded norm by \eqref{Ibound}. The deterministic
solutions have bounded rescaled suprema through $d$ by the row bound,
so their slopes stay in a common compact interval. Gronwall's
inequality in supremum norm gives uniform convergence of these
endpoints to those of the linear system with the same scaled inputs.
Sandwich the required rescaled depth between $m-o(1)$ and $m+o(1)$.
By \eqref{covs} the linear endpoint functional has squared norm
$\int_0^{2d}p^c_u(0)\,du$. Minimizing the norm under one linear
constraint proves \eqref{fixedexplicit}. In the exactly harmonic
case this squared norm is the ordinary one-point variance at age $d$.

For a counterexample choose the same smooth even curvature on both
axes, alternating between $1$ and $2$ on successive intervals
$[2M_i,M_{i+1}/2]$ in absolute slope, where $M_1>4$, $M_{i+1}>4M_i$ and
$M_{i+1}/M_i\to\infty$. Use smooth joins within $[1,2]$ and a
constant near zero. Integrate with $F(0)=0$ to obtain the force.
For $L_i=\sqrt{M_i M_{i+1}}$ and each fixed compact set, the
scaled force differs from $c^{(i)}u$ by $O(M_i/L_i)$ there for
large $i$, where $c^{(i)}$ is the current plateau value. In fact
only the portion below $2M_i$ can contribute to the integration
error. The same fixed-age argument along the two subsequences
gives distinct coefficients. The return integral strictly decreases
as the common linear rate increases, by its Fourier formula.
The reference $m$ belongs to one fixed surface throughout.

\subsection{Growing inner ages and the two coefficients}
We prove the additional evaluation \eqref{growexplicit}. For $H\to
\infty$ define
\begin{equation}\label{static}
 S_H(r)=\min_{\substack{v\in\ell^2\\v(0)=r}}
  \left\{\cH(v)+\frac{\norm v_2^2}{2H}\right\},\qquad
 \cH(v)=\sum_e\big(V_{i(e)}(\nabla_e v)-V_{i(e)}(0)\big),
\end{equation}
with one term per unoriented bond. We first show
$I_H(r)=(1+o(1))S_H(r)$ uniformly for $r>0$.

The Hilbert gradient of $\cH$ is $-b$, and is Lipschitz on
$\ell^2$. Completing the action square gives the lower bound
$\cH(u_H)$, since the difference between the integrals with
$\dot u+\nabla\cH(u)$ and $\dot u-\nabla\cH(u)$, after division
by four, is the energy increase. Dissipation also gives
$\norm{u_H}_2\le\sqrt{2H}\norm f$ for the deterministic input $f$,
by differentiating the norm or by contraction. A convex combination
of these lower bounds on action implies
\begin{equation}\label{staticbounds}
 (1-\delta)S_{2(1-\delta)H/\delta}(r)\le I_H(r)\le S_H(r)
 \qquad (0<\delta<1/2).
\end{equation}
For the lower inequality use evenness and scale down any excess
depth by convexity. For the upper inequality start unforced descent
$z(s)$ at the negative of the minimizer in \eqref{static}. For $t=H/2$
steer $u$ from zero by adding $(z(s)-u(s))/(t-s)$ to its drift
on $0\le s<t$. Monotonicity of $\nabla\cH$ makes
$\norm{z(s)-u(s)}_2^2/(t-s)^2$ nonincreasing, by differentiation.
Thus the steering velocity has norm at most $\norm{z(0)}_2/t$,
the paths meet at $t$ by continuity, and the action paid is at
most $\norm{z(0)}_2^2/(2H)$. Reversing $z$ over the remaining
time pays exactly the energy increase. This proves the upper
inequality.

Existence and uniqueness in \eqref{static} follow by coercivity,
weak lower semicontinuity and strict convexity. Its minimizer solves
\begin{equation}\label{resolvent}
 (H^{-1}-\cL_b)v=q\delta_0,\qquad
 b_e=F_{i(e)}(\nabla_e v)/\nabla_e v\in[\lambda,\Lambda],
\end{equation}
using the tangent value at zero. Here $b_e$ denotes a bond rate.
The resolvent diagonal is comparable to $\log H$ by quadratic
form comparison with the constant-rate operators and
\eqref{fourier}. Indeed for a constant rate the diagonal is the
integral of the return probability against $e^{-s/H}\,ds$, and
the inverse form at $\delta_0$ is the supremum of twice evaluation
minus the original quadratic form. Hence $q\asymp r/\log H$.
For the frozen rates $b_e$ let $G_H=(H^{-1}-\cL_b)^{-1}$.
By the semigroup property and \eqref{heat},
\[
 \norm{G_H\delta_0}_2^2
 =\ip{\delta_0}{G_H^2\delta_0}
 =\int_0^\infty s e^{-s/H}(e^{s\cL_b})_{00}\,ds
 \le C\int_0^\infty\frac{s e^{-s/H}}{1+s}\,ds\le CH .
\]
It follows that
\[
 \norm v_2^2\le CHr^2/\log^2 H,\qquad S_H(r)\asymp r^2/\log H .
\]
For the second estimate compare the functional with the two
constant-rate quadratic ones. Evaluating each functional on the
other minimizer shows that replacing $H$ by any fixed multiple
changes $S_H(r)$ by $O(r^2/\log^2 H)$, with constant depending on
that multiple. First take $H$ large in \eqref{staticbounds}, then
$\delta$ small. This proves the uniform equivalent.

Assume now $w=L^p$ and the force limits of Theorem~\ref{thm:ages}.
Compare \eqref{static} with its quadratic version of rates $c_i$
on the minimizers of both functionals, for $0\le r\le C L$.
For either minimizer the gradient energy outside $2\sqrt H$ is
$O(r^2/\log^2 H)$. Indeed test \eqref{resolvent} with $v$ times
a squared cutoff zero within $\sqrt H$ and one beyond $2\sqrt H$,
with discrete derivative $O(H^{-1/2})$. The source vanishes, and
after absorption the exterior energy is at most $C\norm v_2^2/H$.
Inside, on each bond the energy difference in absolute value is
at most $\eta|\nabla_e v|^2+C_\eta$ by integration of the force
limit. The number of bonds is $O(H)$, with
$H=o(L^2/\log L)$ by \eqref{cutoffs}. The full squared gradient
sum is $O(L^2/\log H)$ by the energy bound, and $\log H\asymp\log L$.
Letting $\eta\downarrow0$ proves an additive error
$o(L^2/\log L)$ uniformly in this range.

Write $V_c=\int_0^\infty p^c_u(0)e^{-u/H}\,du
=g_c\log H+O(1)$ by \eqref{fourier} with these rates.
The quadratic minimum is $r^2/(2V_c)$, attained by the resolvent
column multiplied by $r/V_c$. Since $S_H(r)=O(L^2/\log L)$
uniformly on this range, the relative comparison with $I_H$
also yields an additive $o(L^2/\log L)$ error, including at zero
where both actions vanish. In \eqref{split} we may now minimize
the two quadratic terms. The optimal inner depth is
$yV_c/(V_c+V_*)$ and the sum equals $y^2/(2(V_c+V_*))$,
also when $V_*=0$.
Since $\log H=(\min(p,2)+o(1))\log L$ and
$V_*=(g(p-2)_++o(1))\log L$, this proves \eqref{growexplicit}.

\subsection{Assembly for arbitrary deterministic ages}
\begin{proof}[Completion of Theorems~\ref{thm:main} and \ref{thm:ages}]
The zero-wait and particle conclusions were proved in
Sections~\ref{sec:ray}--\ref{sec:tagwait}. The short surface
competition was proved in Section~\ref{sec:short} and the fixed
age in Proposition~\ref{prop:split}. It remains to justify the
single equivalent \eqref{allages} across the regimes.

On subsequences with $wL\to0$ the marginal cost at every fixed
$z>0$ is supercubic by \eqref{presmall} or the one-point tail
bound, including the impossible reading at zero wait. At $z=0$
the marginal cost is at most $\log2$ by symmetry. Monotonicity
and continuity of $\Phi$ give the result. When $wL\to d\in(0,\infty)$,
\eqref{shorttail} gives the marginal limit $z^2/(4d)$ in cubic
units. Convergence is uniform on $[0,m]$ by monotonicity and
continuity of the limit, using a finite mesh. This proves
\eqref{allages} there too.

Suppose $wL\to\infty$. Every subsequence admits a further one
with $w\to0$, with $w_0\le w\le L^p$ for fixed positive $w_0,p$,
or with $\log U/\log L\to\infty$. In these three cases
\eqref{intermediate} and \eqref{shorttail},
Proposition~\ref{prop:split}, or \eqref{old} and \eqref{oldtail},
respectively, give $C_T(w)\sim\cB_U(mL)=o(L^3)$.
Thus $z\le m-\epsilon$ cannot attain the infimum to leading order.
On the remaining interval the infimum lies between
$\cB_U((m-\epsilon)L)$ and $\cB_U(mL)$. The ratio of these bounds
tends to one as $\epsilon\downarrow0$ after taking limits, by the
quadratic expressions or \eqref{Jincr} and $J_w(mL)\asymp R_0^2$.
The subsequence criterion proves the assertion.
\end{proof}

\section{What conditioning on the reading changes}\label{sec:density}
The optimized formula \eqref{allages} need not give the cost of
the continuation at a prescribed reading. We give a direct test
within the surface model. Conditional probabilities at a level
use the continuous density version constructed below.

\begin{proposition}\label{prop:conditional}
Let $z\ge0$ be fixed. When $wL\to d\in(0,\infty)$ put $\rho=0$.
Alternatively take $w=T^\rho$ with fixed $0<\rho<1$. Then
\begin{equation}\label{conditional}
 \lim_{T\to\infty}-L^{-3}\log\Prob(E_w\mid X_w=-zL)
       =\frac{1}{2A}\int_\rho^1(mx-z)_+^2\,dx .
\end{equation}
In particular at the exact reading zero the fraction of the flat
cubic coefficient left for a power age is $1-\rho^3$.
\end{proposition}

\begin{proof}
Let $\tau=w$ at the short wait and $\tau=\tau_0$ from
Section~\ref{sec:short} at the power age. Split the prelude noise
into the standard normal coordinate $q$ in direction
$\tau^{-1/2}\,\ind_{[w-\tau,w]}\,\delta_0$ and the independent
orthogonal remainder $b$. Denote the normal density by $\varphi$.
At fixed remainder the reading $x_b(q)$ has derivative between
$\sqrt{2\tau}e^{-4\Lambda\tau}$ and $\sqrt{2\tau}$. In fact
\eqref{surfrow} applied to difference quotients converges to the
tangent formula, by continuity of the solutions and bond rates,
first restricting the jump expansion to boundedly many jumps.
The no-jump term gives the lower bound. The same argument gives
continuity of the derivative. Thus $x_b$ is onto and has a unique
inverse value $q_z$ at $-zL$. The density of the reading there
is the expectation over $b$ of
\[
 D_z(b)=\frac{\varphi(q_z)}{x_b'(q_z)} .
\]
Write $E(b,q)$ for success with these prelude coordinates and
the original fresh noise. Changing variables in the scalar integral
gives the conditional version
\begin{equation}\label{densityratio}
 \Prob(E_w\mid X_w=-zL)
   =\frac{\E[D_z(b)\,\ind_{E(b,q_z)}]}{\E D_z(b)} .
\end{equation}
The numerator averages over both the remainder and the fresh noise.
The denominator is positive. The ratio is continuous in the level
at fixed horizon.
Indeed every later reading given the prelude has no atom, by
varying a last local coordinate over a short part of the final
unit before it. Thus continuity of solutions and dominated
convergence apply to the finite intersection.

We describe the fresh comparison needed in both cases. Set
$J_0=e^{\sqrt L}$ at the short wait and $J_0=w e^{\sqrt L}$
at the power age. In both cases $S_0\le J_0<T$ eventually and
$\log J_0/L\to\rho$. Let $\Phi_\rho(z)$ be the right side of
\eqref{conditional}. For the fresh process $Z$ the probability of
staying above $-zL-o(L)$ at the integer ages in $[J_0,T]$ is at
most $\exp((-\Phi_\rho(z)+o(1))L^3)$. Indeed apply \eqref{need}
on $[e^{\theta L},T]$ for any $\rho<\theta<1$, enlarge with any
smaller positive action and let $\theta$ decrease to $\rho$.
If the integral vanishes the bound is trivial. Conversely use
$s_*=\log J_0$ in \eqref{lift}. By \eqref{suff} the fresh
trajectory then clears $-zL+\epsilon L$ on $[J_0,T]$ with
probability tending to one for action at most
$(\Phi_\rho(z)+O(\epsilon)+o(1))L^3$.

\paragraph{Short wait.}
At $q=0$ the bound \eqref{prebound} holds on a typical set of
remainders. Projection onto the orthogonal complement contracts
the shift norm and preserves sign symmetry. Enlarge this set
\emph{in the remainder space} by $L^2$, leaving probability at
most $e^{-cL^4}$ outside. At the origin the additional height at
$q=0$ is at most $CL^2 w^{3/2}$, because the row differs from
the constant origin pulse $\sqrt2\,\ind_{[0,w]}\,\delta_0$ in norm
by $O(w^{3/2})$. Indeed at lag $u$ the probability of any jump
is at most $4\Lambda u$, and the shift is orthogonal to the pulse.
Thus $x_b(0)=o(L)$ throughout the enlargement. The derivative
bounds show uniformly there that
\[
 |q_z|=O(L^{3/2}),\qquad
 q_z^2/2=z^2 L^2/(4w)+o(L^3).
\]
The density contribution outside is at most
$Cw^{-1/2}e^{-cL^4}$. On the enlargement, at $q_z$ and with
any common future input the error from a fresh comparison at
age $j$ is at most
\[
 C\sqrt{wL}+C(L^2+|q_z|)\sqrt{w/(1+j)}
\]
by \eqref{prebound} and \eqref{smemory} applied from the original
typical remainder. This is $o(L)$ beyond $J_0$, so the fresh
necessary bound applies uniformly. On the original typical set
the $L^2$ term drops out and the early error is $O(L)$.
To the sufficient fresh input add positive dyadic inputs as in
Proposition~\ref{prop:ray} through $J_0$ with $B L$ in place of
$B\log L$. They dominate that error and the free early maximum,
which is $\Op(\sqrt L)$ by the height tails. Their squared norm
is $O(L^{5/2})$, including $O(\sqrt L)$ bands. The cross term
with the late input is $o(L^3)$. Apply \eqref{CM} on the fresh
noise. The construction works on the original typical remainders,
where the density has the same uniform exponential estimate
as on the enlargement. For the upper bound on the joint density,
the fresh obstruction is independent of $b$ and the discarded
density is negligible even at cubic speed. Consequently, after
removing the slack,
\[
 \begin{aligned}
 -\log \E D_z(b)&=z^2L^2/(4w)+o(L^3),\\
 -\log \E[D_z(b)\,\ind_{E(b,q_z)}]
    &=z^2L^2/(4w)+\Phi_0(z)L^3+o(L^3).
 \end{aligned}
\]
Subtracting in \eqref{densityratio} proves \eqref{conditional}.

\paragraph{Power age.}
The marginal density lies between $e^{-C_z L^2}$ and $C$, by
restricting for the lower bound to $|x_b(0)|\le L$, a typical
event by the height bound. In the joint density discard $|q_z|>L^2$
at cost in density at most $Ce^{-L^4/2}$. The effect of the
remaining scalar at $j\ge J_0$ is $O(L^2/j)$ by \eqref{heat}.
For the other prelude memory on $j\in[n,2n]$ use the pathwise
upper bound
\[
 C\sum_x n^{-1} e^{-c|x|/\sqrt n}|X_w(b,0)(x)|
\]
where $X_w(b,0)$ denotes the state at zero scalar. Its mean is
$O(\sqrt L)$ and its Lipschitz constant in the remainder space
is at most $C\sqrt{w/n}$. Indeed the weights have $\ell^2$ norm
$O(n^{-1/2})$, and the prelude difference has terminal
$\ell^2$ norm at most $\sqrt{2w}$ times the input norm by
contraction. The probability that the bound exceeds $L^{3/4}$
on any dyadic interval covering $[J_0,T]$ is
at most $CL\exp(-c L^{3/2}e^{\sqrt L})$, since $n\ge J_0/2$.
The density weight is bounded above by a constant. Off the
discarded sets success implies the fresh event just bounded,
with an $o(L)$ loss independent of the future. Division by the
marginal density therefore costs at most $O_z(L^2)$ in the
logarithm, proving necessity.

For sufficiency add an input of size $M L/w$ on $[w/4,w/2]$
in a ball of radius $C\sqrt w$ at zero. This belongs to the
remainder space and costs $O_M(L^2)$. By \eqref{heat} its rise
at $w$ lies between $cML$ and $C'ML$ for large fixed ball factor.
The rise is bounded everywhere by $C'ML$ by mass. Its change
from $w$ through $w+\delta w$ at zero is at most
$C''ML\delta^{\alpha/2}$ by interior H\"older regularity after
the forcing has ended. The solution at zero scalar with ordinary
future noise has heights bounded in absolute value by $C_0 L$
at all the test points and at $w$, with high probability by
the height tail. Choose $M$ sufficiently large depending on
$C_0,z$. The inverse scalar at the shifted remainder is negative,
with magnitude between $c' ML$ and $C_z' ML$. By the pulse
estimate it gains at least $c'' ML$ in every increment. Choosing
$\delta>0$ small after $M$, these bounds win through $\delta w$.

From $\delta w$ to $J_0$ the possible deficit is $O_{M,z}(L)$
by the same supremum bounds. Use the positive dyadic inputs on
the future noise at these scales, starting with the dyadic band
containing $\delta w$. They cost $O_{M,z,\delta}(L^{5/2})$ in
squared norm. Beyond $J_0$, the two added prelude components have
vanishing memory by \eqref{smemory} since their norms are $O_{M,z}(L)$.
The unshifted remainder memory has the high probability estimate
just proved, uniformly for all future inputs. Thus the sufficient
fresh input with fractional margin works, with the earlier
inequalities preserved by positivity.

Apply \eqref{CM} on the product of the remainder and future
noises to success at the inverse scalar with $|q_z|\le C_z' ML$.
All changes in this product are deterministic. The inverse scalar
itself enters only through the density weight, bounded below there
by $e^{-O_{M,z}(L^2)}$. All extra costs, including the cross term
of the future inputs, are $o(L^3)$. Dividing by the marginal
density and removing the fractional margin proves the result.
\end{proof}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}